\documentclass[11pt,twoside,a4paper]{article}
\usepackage[width=160mm,height=240mm,headheight=14pt,headsep=8mm,centering]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\IfFileExists{rsfs10.tfm}{\usepackage{mathrsfs}}{\let\mathscr\mathcal}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[unicode,colorlinks=true,bookmarksnumbered=true]{hyperref}
\hypersetup{allcolors=black, linkcolor=black, citecolor=black, urlcolor=black,
 pdftitle={Sharp Mass Threshold, Unweighted Scattering and Blowup Classification for Centered Focusing Davey--Stewartson I},
 pdfauthor={Qian Peng and Peiwei Wu},
 pdfsubject={Nonlinear dispersive equations}}
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\theoremstyle{definition}
\newtheorem*{definition}{Definition}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\DeclareMathOperator{\sech}{sech}
\DeclareMathOperator{\rank}{rank}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\mbox{\textup{doi:\nolinkurl{#1}}}}}
\title{\Large\bfseries Sharp Mass Threshold, Unweighted Scattering\\
and Blowup Classification for\\
Centered Focusing Davey--Stewartson I}

\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.} \and Peiwei Wu}
\date{2027-01-02}

\begin{document}
\maketitle
\begin{abstract}
For the centered focusing Davey--Stewartson I system, we prove that every unweighted \(L^2(\mathbb{R}^2)\) datum of mass below \(M_c=2\pi\sqrt{3}\) generates a global solution that scatters in both time directions.
The spacetime \(L^4\) norm is finite, and \(H^1\) data scatter in \(H^1\).
At \(M_c\) these conclusions hold for inverse kernels of rank at least two.
The rank-one case at \(M_c\) yields two independent scalar quintic Schr\"odinger equations.
In each time direction the first pseudoconformal singularity of either factor ends the common lifespan.
On an infinite regular ray, scattering fails exactly when at least one factor is a traveling solitary wave.
Thus one coordinate can concentrate while the other stays regular.
We construct the flow by strong approximation and prove that all kernel singular values are conserved.
We determine the sharp Hamiltonian inequality and its optimizers.
At arbitrary mass, scattering is equivalent to a spacetime bound for the half derivatives of the two marginal densities.
To prove this bound without weights, we transport profiles by a common Hermitian potential, estimate their flux at equal positions and apply a frequency truncation to a Morawetz identity in mass coordinates.
\end{abstract}

\pdfbookmark[1]{Introduction}{intro}
\section*{Introduction}
How much mass is needed to prevent a localized wave from dispersing?
For the centered focusing Davey--Stewartson I system the least such mass is \(2\pi\sqrt{3}\).
Below it, every \(L^2\) datum scatters in the strong approximation flow.
At that mass one coordinate can collapse while the other marginal remains regular.
A common pseudoconformal transformation of a standing wave would instead concentrate both coordinates at the same rate.

The boundary values matter here. We take the end values of each transverse primitive to be opposite.
Setting one end to zero changes the potential by a multiple of the derivative of a marginal density.
This difference lets us separate the two evolutions.

We associate to the wave a Hilbert--Schmidt kernel with conserved singular values.
A moving frame represents each marginal as twice the squared norm of a Hilbert-valued function on a line.
At threshold, failure of scattering forces its values into a single component line, which a second positive singular value precludes.

Without spatial weights the Morawetz estimate misses low frequencies of the marginals, and even profiles crossing at large relative velocity can impart a nonvanishing impulse.
We therefore estimate their flux at coincident positions under a common potential.

\subsection*{Equation and normalization}
Write \(X=(u,v)\in\mathbb{R}^2\) and \(\rho=|q|^2\). Define
\[
 I_v h(u,v)=\int_{-\infty}^v h(u,y)\,dy,\qquad
 J_v h(u,v)=I_v h(u,v)-\frac12\int_{\mathbb{R}}h(u,y)\,dy
\]
and define \(I_u,J_u\) by interchanging the coordinates. Our equation is
\begin{equation*}\tag{C}\label{eq:C}
 i q_t+\Delta q+(S\rho)q=0,\qquad S=\partial_u J_v+\partial_v J_u .
\end{equation*}
In particular \(\Delta=\partial_u^2+\partial_v^2\). With \(T=\partial_u I_v+\partial_v I_u\), the two marginal densities satisfy
\[
 m(u)=\int_{\mathbb{R}}\rho(u,v)\,dv,\qquad
 n(v)=\int_{\mathbb{R}}\rho(u,v)\,du,\qquad
 (T-S)\rho=\tfrac12(m'+n').
\]
We suppress time in spatial formulas. Integrals without a domain are over the full space of the variables in question. Set
\[
 \begin{gathered}
 M=\int\rho,\qquad K=\int|\nabla q|^2,\qquad
 P=\int\rho\,S\rho,\qquad E=K/2-P/4,\\
 M_c=2\pi\sqrt{3},\qquad
 \mathcal{V}=\int |X|^2\rho,\qquad
 \Sigma=H^1(\mathbb{R}^2)\cap L^2(|X|^2\,dX).
 \end{gathered}
\]
By scattering at either end of time we mean existence on the corresponding ray and convergence \(q(t)-e^{it\Delta}q_\pm\to0\) in \(L^2\), unless a stronger topology is specified.

\subsection*{Background and normalization in the literature}
Ghidaglia and Saut~\cite{GS} studied the Cauchy problem for the Davey--Stewartson systems.
For the elliptic--hyperbolic system Hayashi~\cite{Hayashi} proved local existence and uniqueness in \(H^2\) without smallness of the data.
At mass regularity the two poles of the multiplier of \(S\) make the very interpretation of the nonlinearity an issue.
We first construct the flow and then identify its conservation laws.

Garagash and Pogrebkov~\cite{GP} constructed a spectral transform for Hamiltonian DS-I and derived closed nonlinear evolution equations for the spectral data.
Nizhnik~\cite[Theorem~1.1 and (1.4)--(1.6)]{NizhH} gave the Hamiltonian formulation with skew primitives.
Setting both mean traces in that formulation to zero and multiplying its field by \(\sqrt{2}\) gives \eqref{eq:C}.
The rank-one reconstruction also has a precedent in Nizhnik~\cite[(4.14), (5.1)--(5.2)]{NizhR}.
Section~\ref{sec:8.2} gives the precise reparametrization.
Here we prove the kernel correspondence on the full mass space, derive the two commuting row flows and use their conserved singular values to detect concentration.

Boiti, L\'eon and Pempinelli~\cite{BLP} constructed explicit waves by B\"acklund transformations.
Section~\ref{sec:8.2} identifies the decaying optimizer in the Wronskian variables of Pempinelli's Hamiltonian construction~\cite{Pemp}.
Frauendiener, Klein, Muhammad and Stoilov~\cite{FKMS} studied stationary waves, dispersion and collapse numerically.
Their characteristic-coordinate equation~(3) has \(2\Delta\) and the centered primitives of~(4), in the preprint numbering.
If \(\Psi(\tau,\xi,\eta)\) denotes that field, then
\[
 q(t,u,v)=2^{-1/2}\Psi(t/2,u,v),\qquad
 \int|\Psi|^2\,d\xi\,d\eta=2M(q).
\]
Thus the threshold in characteristic-coordinate mass is \(4\pi\sqrt{3}\).
With \(\xi=x-y,\ \eta=x+y\) one instead has \(\int|\Psi|^2\,dx\,dy=M(q)\).
These conversions refer to the displayed characteristic equation and fix both the time and mass conventions.

For the scalar mass-critical Schr\"odinger equation, Weinstein~\cite{Weinstein} identified the sharp interpolation threshold and Merle~\cite{Merle} classified minimal-mass finite-time blowup in the energy space.
Dodson proved scattering below the ground-state mass~\cite{Dodson15} and classified the threshold blowup solutions for the focusing quintic on the line~\cite[Theorem~5]{Dodson24}.
We give the scalar energy-space argument needed for the finite-variance analysis.
For general rank-one \(L^2\) data we invoke the latter classification.
For higher rank the matrix primitive in \eqref{eq:14} couples the components.
We give the inverse estimate behind the linear profile theorem of Carles and Keraani~\cite{CK} in the form needed for Hilbert-valued rows, then prove the estimates for the coupled dynamics.

\subsection*{Main results}
\begin{theorem}[Flow and conservation]\label{thm:flow}
For each \(q_0\in L^2(\mathbb{R}^2)\), \eqref{eq:C} has a unique maximal strong approximation solution in the sense of Section~\ref{sec:4}.
It belongs locally in time to \(L^4_{t,X}\), preserves mass and depends smoothly, over the reals, on the data in \(C_tL^2\) on compact intervals of existence.
Small \(L^2\) data scatter in both directions.
In \(H^1\) the solution is unique among distributional solutions in \(C_tH^1\) and conserves both momenta and both directional energies.
On \(\Sigma\) one has \(\mathcal{V}''=16E\).
\end{theorem}

\begin{theorem}[Sharp inequality and subcritical evolution]\label{thm:sharp}
Every \(q\in H^1(\mathbb{R}^2)\) satisfies
\[
 |P(q)|\le \frac{2M(q)}{M_c}K(q),\qquad
 E(q)\ge\tfrac12(1-M(q)/M_c)K(q).
\]
The constant is sharp.
Section~\ref{sec:6} describes all equality cases.
At mass \(M_c\) each upper optimizer generates a standing wave of frequency \(K/M_c>0\).
If \(M(q_0)<M_c\), all \(H^1\) data give global, uniformly \(H^1\)-bounded solutions.
All finite-variance \(L^2\) data below \(M_c\) scatter both ways with finite global \(L^4_{t,X}\) norm.
For data in \(\Sigma\) the convergence is in \(H^1\).
\end{theorem}

To state the threshold alternatives, view the inverse image \(h=\mathcal{B}q\) under the map \(\mathcal{D}\) of \eqref{eq:2} as an integral kernel from the \(v\)-line to the \(u\)-line.
Its rank is conserved, as are all its singular values.
Every rank condition below refers to this kernel.

\begin{theorem}[Threshold dynamics]\label{thm:threshold}
Suppose \(M(q_0)=M_c\).
\begin{enumerate}
\item If \(\rank\mathcal{B}q_0\ge2\), the \(H^1\) evolution is global and uniformly bounded for \(H^1\) data.
Finite-variance \(L^2\) data of this rank scatter in both directions with finite spacetime \(L^4\) norm.
\item In rank one the solution has the form \eqref{eq:39} with two scalar quintic factors of mass \(M_c/2\).
For \(H^1\) data or finite-variance \(L^2\) data, a finite time \(T\) is an endpoint precisely when at least one factor is a conformal soliton \eqref{eq:41} singular at \(T\) and neither factor has a singularity between the initial time and \(T\).
The other factor may be regular through that time or singular at the same time.
\item For finite-variance data on an infinite regular ray, scattering fails precisely in rank one with at least one traveling soliton factor \eqref{eq:42}.
In this case the spacetime \(L^4\) integral on the ray diverges.
\end{enumerate}
\end{theorem}

Negative energy forces finite-time blowup in both directions for data in \(\Sigma\). Such data exist at each \(M>M_c\).
At every positive mass there are also Schwartz data whose intensity has a unique critical point, a strict maximum, and which scatter both ways.
The construction in Section~\ref{sec:9} uses a cubic phase.

\begin{theorem}[Marginal criterion]\label{thm:criterion}
At any mass, two-sided scattering is equivalent to
\[
 |D_u|^{1/2}m\in L^2(I\times\mathbb{R}_u),\qquad
 |D_v|^{1/2}n\in L^2(I\times\mathbb{R}_v)
\]
on the maximal lifespan \(I\), where \(|D_x|\) has Fourier symbol \(|\xi|\).
Scattering implies finite global \(L^4_{t,X}\) norm and, for \(H^1\) data, scattering in \(H^1\).
A sufficiently small operator norm of \(\mathcal{B}q_0\), depending only on a mass bound, suffices.
At every mass \(0<M\le M_c\), two-sided scattering data form a relatively open dense set in the mass sphere, both in \(L^2\) and in \(H^1\) with its own topology.
\end{theorem}

The next theorem removes the spatial decay assumptions from the scattering and classification results of Theorems~\ref{thm:sharp} and~\ref{thm:threshold}.
Throughout, \(L^2\) solutions are understood in the strong approximation class of Theorem~\ref{thm:flow}.

\begin{theorem}[Unweighted scattering and classification]\label{thm:unweighted}
Let \(q_0\in L^2(\mathbb{R}^2)\), \(M=M(q_0)\le M_c\).
\begin{enumerate}
\item If \(M<M_c\), or if \(M=M_c\) and \(\rank\mathcal{B}q_0\ge2\), the solution is global, has finite \(L^4_{t,X}\) norm and scatters in both directions.
For \(q_0\in H^1\) it scatters in \(H^1\).
\item If \(M=M_c\) and \(\rank\mathcal{B}q_0=1\), the factors in \eqref{eq:39} have mass \(m_c=M_c/2=\pi\sqrt{3}\) each.
The lifespan is the intersection of their maximal intervals containing the initial time.
In either time direction a finite endpoint occurs exactly at the first pseudoconformal singularity \eqref{eq:41} of one or both factors.
On an infinite regular ray, nonscattering is equivalent to the presence of a traveling soliton \eqref{eq:42} in at least one factor.
On a scattering ray the same \(L^4\) and \(H^1\) conclusions as in part~1 hold.
\end{enumerate}
\end{theorem}

\paragraph{Why weights can be removed.}
The marginal criterion of Theorem~\ref{thm:criterion}, in the form \eqref{eq:47}, measures half a derivative over the entire maximal interval.
The energy-space Morawetz identity controls a full derivative, which misses the low frequencies.
A second difficulty is that two profiles crossing at high relative velocity can exert a nonvanishing impulse on each other.
Consequently we transport all profiles by the same time-dependent potential.
A flux identity for a product of two rows, evaluated where their positions agree, then controls the missing half derivative.
It lets us compare profiles with autonomous solutions in order of decreasing frequency width.
For the resulting compact trajectory we return to the Morawetz identity, this time with an estimate for the error of truncating the density.

\paragraph{Organization.}
Sections~\ref{sec:1}--\ref{sec:4} construct the two changes of variables and the flow.
Sections~\ref{sec:5}--\ref{sec:8} prove the conservation laws, sharp inequality and finite-variance results.
Section~\ref{sec:9} treats supercritical examples.
Sections~\ref{sec:10} and~\ref{sec:11} give the original action identity and the scattering criterion at arbitrary mass.
Sections~\ref{sec:row}--\ref{sec:compact} show that a first failure of the unweighted bound would give a single row with compact orbit modulo symmetries.
Sections~\ref{sec:cut}--\ref{sec:rigid} exclude such an orbit, and Section~\ref{sec:return} completes the proof of Theorem~\ref{thm:unweighted}.

\section{\texorpdfstring{T\kern0.04em wo}{Two} changes of variables}\label{sec:1}

\subsection{The derivative loss}\label{sec:1.1}

The symbol of \(S\) is \(\xi_u\,\mathrm{pv}(1/\xi_v)+\xi_v\,\mathrm{pv}(1/\xi_u)\), with the odd primitive convention.
Neither pole can be discarded.
There is nevertheless an elementary bound for the complete nonlinearity.
A row of an \(H^1\) function has \(L^2_v\) norm bounded uniformly in \(u\), by the fundamental theorem of calculus applied to its squared norm.
Thus
\[
  \|h I_v(f_u\bar g)\|_2\le
   \|h\|_{L^\infty_u L^2_v}\|g\|_{L^\infty_u L^2_v}\|f_u\|_2.
\]
The other end of integration satisfies the same estimate.
Expansion gives local Lipschitz continuity of \(N(q)=(S|q|^2)q\) and its one-sided analogue from \(H^1\) to \(L^2\).
The estimate loses one derivative.
Iterating the equation in \(H^1\) therefore requires a different estimate.

We first solve an auxiliary problem with \(T\) in place of \(S\).
An invertible integral transformation over the lower left corner of each point conjugates this problem to the free equation.
Returning to \(S\) leaves two scalar potentials, one on each line.
On either line the other variable serves as a Hilbert space of components.
A moving frame then removes the local derivative.
The resulting quintic term contains a primitive of a differentiated product, which bilinear Schr\"odinger smoothing controls at mass regularity.

\subsection{A finite matrix calculation}\label{sec:1.2}

Write \(h(u,v)=a(u)b(v)\) for a finite sum of products of Schwartz functions, with \(a\) a row of length \(d\) and \(b\) a column. Set
\[
  A=\int_{-\infty}^u a^*a,\qquad C=\int_{-\infty}^v bb^*,\qquad
   R=(I+CA)^{-1},\quad W=aRb,\quad \Phi=\log\det(I+CA).
\]
The determinant equals \(\det(I+C^{1/2}AC^{1/2})\ge1\), by the identity \(\det(I+UV)=\det(I+VU)\) obtained by block elimination.
The matrix \(D=RC=C(I+AC)^{-1}\) is Hermitian.
Differentiation gives
\begin{equation}\label{eq:1}
  \begin{gathered}
   R_u=-Da^*aR,\qquad D_u=-Da^*aD,\qquad \Phi_u=aDa^*,\\
   D_v=Rbb^*R^*,\qquad \Phi_{uv}=|W|^2 .
   \end{gathered}
\end{equation}
For the fourth identity use \(I-AR C=(I+AC)^{-1}\) in the derivative of \(RC\).
Thus \(q=\sqrt{2} W\) has exactly the potentials \(2\Phi_{uu},2\Phi_{vv}\), since \(\Phi\) and its transverse derivatives vanish at the corresponding lower ends.

Evolve \(a,b\) freely in their respective variables.
To see the \(u\) contribution, differentiate in time only through \(a,A\), denoting this derivative by \(\partial_{t_u}\).
With \(p=\Phi_u\) one has
\[
  \begin{aligned}
   iA_{t_u}&=a_u^*a-a^*a_u,\qquad W_u=a_uRb-pW,\\
   iW_{t_u}&=-a_{uu}Rb-(aDa_u^*)W+p\,a_uRb,\\
   W_{uu}&=a_{uu}Rb-(a_uDa^*)W-p_u W-pW_u,\\
   p_u&=a_uDa^*+aDa_u^*-p^2 .
   \end{aligned}
\]
Adding yields \(iW_{t_u}+W_{uu}=-2\Phi_{uu}W\).
Transposing \(h\) exchanges \(a,b\) with \(b^{\mathsf{T}},a^{\mathsf{T}}\), and \(R\) with \(R^{\mathsf{T}}\), so the \(v\) calculation gives \(-2\Phi_{vv}W\).
This proves the equation with \(T\) in place of \(S\) for \(\sqrt{2} W\).

\subsection{The map on arbitrary kernels}\label{sec:1.3}

Regard \(h\in L^2(\mathbb{R}^2;\mathbb{C})\) as the kernel of an operator from the \(v\) line to the \(u\) line, acting by integration without conjugating the input.
For each corner \((u,v)\) let \(J=J_{u,v}\) denote the restriction of the kernel to \((-\infty,u)\times(-\infty,v)\), and let
\[
  \alpha=h(u,\cdot)|_{(-\infty,v)},\qquad
   \beta=h(\cdot,v)|_{(-\infty,u)},\qquad
   \Gamma(J)=J^*(I+JJ^*)^{-1}.
\]
Rows act by integration as above. Define the dressing map
\begin{equation}\label{eq:2}
  \mathcal{D}(h)=\sqrt{2}\,\mathcal{R}(h),\qquad
                \mathcal{R}(h)(u,v)=h(u,v)-\alpha \Gamma(J)\beta .
\end{equation}
All row and column restrictions exist almost everywhere.
Operators can be extended by zero to fixed lines, and the resolvent in \eqref{eq:2} depends continuously on the restricted kernel, giving measurability.

For \(h=ab\) write \(J=U V\), where \(U\) has rows \(a\) and \(V\) has columns \(b\) on the restricted lines.
Then \(U^*U=A,\ VV^*=C\).
Substitution in \eqref{eq:2} gives \(a(I+CA)^{-1}b\) for \(\mathcal{R}(h)\), using \(I-VJ^*(I+JJ^*)^{-1}U=(I+CA)^{-1}\).
In particular the answer is independent of the factorization.

Write \(a_h(u)=\|h(u,\cdot)\|_2,\ b_h(v)=\|h(\cdot,v)\|_2\).
On \(\|h\|_2\le L\), \(\|J\|_{\mathrm{op}}\le\|J\|_{\mathrm{HS}}\le L\) by Cauchy--Schwarz and \(\|(I+JJ^*)^{-1}\|\le1\) by positivity.
Also \(\|\Gamma(J)\|\le1/2\), since \(4JJ^*\le(I+JJ^*)^2\).
Thus
\begin{equation}\label{eq:3}
  |\mathcal{R}(h)-h|\le\tfrac12 a_h b_h .
\end{equation}
For \(\|J\|,\|\widetilde J\|\le L\),
\begin{equation}\label{eq:4}
  \|\Gamma(J)-\Gamma(\widetilde J)\|\le(1+2L^2)\|J-\widetilde J\|_{\mathrm{HS}},
\end{equation}
by subtracting inverses.
These estimates and \(\|a_f b_g\|_{L^2_{u,v}}=\|f\|_2\|g\|_2\) show that \(\mathcal{R}\) is Lipschitz on every \(L^2\) ball.

It is real \(C^\infty\) there with bounded derivatives of each positive order.
Indeed for a perturbation of Hilbert--Schmidt norm \(\delta\) the change of \(JJ^*\) has norm at most \(2L\delta+\delta^2\).
For this quantity below one the resolvent has a uniformly convergent Neumann expansion in the perturbation and its adjoint.
Multiplying by the two exterior factors in \eqref{eq:2} gives convergence in \(L^2\) by the same product estimate.
This also justifies differentiation as a real map.

For finite sums, integrating \eqref{eq:1} over the plane and using the eigenvalues \(\mu_j\ge0\) of \(C_\infty^{1/2}A_\infty C_\infty^{1/2}\) gives
\[
  \|\mathcal{R}(h)\|_2^2=\sum_j\log(1+\mu_j),\qquad
   \sum_j\mu_j=\|h\|_2^2 .
\]
The product of \(1+\mu_j\) dominates \(1+\sum\mu_j\). Density and continuity therefore give, for every kernel,
\begin{equation}\label{eq:5}
  \log(1+\|h\|_2^2)\le\|\mathcal{R}(h)\|_2^2\le\|h\|_2^2.
\end{equation}
The lower bound will control the size of the inverse image solely in terms of mass.

\subsection{Surjectivity, injectivity and stability}\label{sec:1.4}

For fixed \(u\) set \(H=h|_{(-\infty,u)\times\mathbb{R}}\).
Equation \eqref{eq:2} acts on the current row \(r=h(u,\cdot)\) via \(\mathcal{R}(h)(u,\cdot)=(I-V_H)r\), where
\[
  (V_H r)(v)=r|_{s<v}\, \Gamma(H|_{s<v})\, H(\cdot,v).
\]
Here \(s\) denotes the column variable, and \(\Gamma\) acts on the same truncated spaces as in \eqref{eq:2}.
With \(b(v)=\|H(\cdot,v)\|_2\),
\[
  |(V_H r)(v)|\le b(v)\int_{s<v} b(s)|r(s)|\,ds .
\]
Indeed the row of \(H^*\) at \(s\) has norm \(b(s)\), and the inverse is a contraction.
The \(j\)-fold iterate for \(j\ge1\) is dominated by a kernel
\[
  \mathbf{1}_{s<v}\,b(v)b(s)\frac{(\int_s^v b^2)^{j-1}}{(j-1)!}.
\]
This follows by ordered integration. On \(\|H\|_2\le L\), summing the operator norms using the Hilbert--Schmidt bound yields
\begin{equation}\label{eq:6}
  \|(I-V_H)^{-1}\|\le 1+L^2e^{L^2},\qquad
   \|V_H-V_{\widetilde H}\|\le C_L\|H-\widetilde H\|_2 .
\end{equation}
The second bound follows from \eqref{eq:4} and integration of the squared column norms.
The same expansion as for \eqref{eq:2} shows that \(H\mapsto V_H\) is smooth in operator norm.

For \(h,g\) in the ball let \(d(u)=\|h(u,\cdot)-g(u,\cdot)\|_2\) and \(e(u)=\|(\mathcal{R}(h)-\mathcal{R}(g))(u,\cdot)\|_2\).
Subtracting the row formulas and using \eqref{eq:6},
\[
  d(u)\le C_L e(u)+C_L a_g(u)\left(\int_{-\infty}^u d(w)^2\,dw\right)^{1/2}.
\]
Put \(d_*(u)=\int_{-\infty}^u d(w)^2\,dw\). Squaring yields
\[
  d_*'(u)\le 2C_L^2 e(u)^2+2C_L^2 a_g(u)^2 d_*(u).
\]
Multiplying by \(\exp(-2C_L^2\int_{-\infty}^u a_g^2)\) and integrating from \(-\infty\) to \(+\infty\) gives
\begin{equation}\label{eq:7}
  \|h-g\|_2\le C'_L\|\mathcal{R}(h)-\mathcal{R}(g)\|_2.
\end{equation}
This proves injectivity.
By \eqref{eq:5} any sequence with convergent images is bounded, hence Cauchy by \eqref{eq:7}.
Thus the image is closed.

For openness, the derivative in direction \(k\) has current-row term \((I-V_H)k(u,\cdot)\) and history term \(-DV_H[k|_{w<u}]h(u,\cdot)\).
Inverting the current-row factor leaves an operator \(I-W_h\) where the real-linear \(W_h\) satisfies
\[
  \|(W_h k)(u,\cdot)\|_2^2\le C_L^2 a_h(u)^2\int_{-\infty}^u a_k(w)^2\,dw.
\]
Indeed \eqref{eq:6} bounds the differential of \(V_H\).
Inductively integrating this inequality up to any \(u\) bounds the squared \(L^2\) norm of \(W_h^j k\) on the past by
\(\|k\|_2^2(C_L^2\int_{-\infty}^u a_h^2)^j/j!\). Thus \(\sum_{j\ge0}W_h^j\) converges in operator norm.

The inverses of the row factors in \eqref{eq:6} are measurable by their series and uniformly bounded.
The derivative is consequently invertible on real \(L^2\).
The Banach inverse function theorem makes the image open.
The nonempty open and closed image is the whole connected space.

Thus \(\mathcal{D}\) is a smooth bijection with smooth inverse \(\mathcal{B}\).
Both maps are Lipschitz on bounded sets by \eqref{eq:5}--\eqref{eq:7}.
Their derivatives of every positive order are bounded on balls, for \(\mathcal{B}\) by differentiating \(\mathcal{D}\mathcal{B}=I\) and using the preceding inverse bounds.
In particular
\begin{equation}\label{eq:8}
  \|\mathcal{B}q\|_2^2\le e^{M(q)/2}-1.
\end{equation}
The change of variables is therefore nonsingular at \(M_c\).

\subsection{Differential identity}\label{sec:1.5}

Both coordinate maps commute with translations.
This follows by moving the two integration limits along with the translated kernel in \eqref{eq:2}.
They also commute with multiplication by \(e^{i\theta(u)+i\psi(v)}\) for real measurable \(\theta,\psi\), since the two factors are unitary multipliers on the lines and all interior multipliers cancel with their adjoints.
These identities for the inverse follow from bijectivity.

In particular a translation orbit of class \(C^k\) in \(L^2\) is carried to another such orbit.
By Fourier transformation this characterizes \(H^k\) for integers \(k\ge1\), as the derivatives at zero are the distributional derivatives in \(L^2\), and the converse follows by dominated convergence.
The chain rule proves continuity on \(H^k\) and boundedness on bounded subsets using the derivative bounds above.

The same argument for the joint translation and modulation orbit characterizes the Schwartz space by \(X^\gamma\partial^\delta h\in L^2\) for all multi-indices.
Indeed differentiating the orbit gives these quantities, and the resulting weighted \(L^\infty\) bounds follow from Fourier inversion and \(\|(1+|\xi|^2)^{-1}\|_2<\infty\) in dimension two.
Thus both maps preserve the Schwartz class.

For every \(h\in H^2\), with \(q=\mathcal{D}h\), one has
\begin{equation}\label{eq:9}
  D\mathcal{D}(h)[i\Delta h]=i\Delta q+i(T|q|^2)q.
\end{equation}
Here \(D\) denotes the real Fr\'echet derivative.
For finite sums of Schwartz products this was proved in Section~\ref{sec:1.2} by differentiation at \(t=0\).
Density of these sums in \(H^2\) follows by truncating the Fourier transform to a box, approximating by rectangular simple functions there, and smoothing each one-dimensional factor in a slightly larger box.
The preceding continuity, \eqref{eq:2} and Section~\ref{sec:1.1} pass the equality to \(H^2\).

There is an additional covariance.
Multiplication of \(h\) by \(e^{i\theta(u)+i\psi(v)}\) commutes with the dressing map.
Thus for any real bounded \(V=V_1(u)+V_2(v)\),
\[
  D\mathcal{D}(h)[-iVh]=-iVq.
\]
The same holds whenever the right and left products belong to \(L^2\), by differentiating the unitary orbits.
Consequently \eqref{eq:C} in \(h=\mathcal{B} q\) coordinates becomes
\begin{equation}\label{eq:10}
  i h_t+h_{uu}+h_{vv}-(p_u'(u)+p_v'(v))h=0,\qquad
   p_u=m/2,\quad p_v=n/2.
\end{equation}
Here the subscript labels a line, and a prime differentiates on that line.
Thus the multiplication potential in the Hamiltonian is \(+p_u'+p_v'\).

Let \(a(x)\) be the row \(h(u,\cdot)\) for \(x=u\), with values in a separable complex Hilbert space written as rows.
Use the transposed kernel for \(x=v\).
In either direction define
\begin{equation}\label{eq:11}
  A(x)=\int_{-\infty}^x a^*a,\quad D=(I+A)^{-1},\qquad p(x)=aDa^*.
\end{equation}
Indeed, in a finite orthonormal basis for the other line the full Gram matrix \(C_\infty\) in \eqref{eq:1} is the identity.
Integrating \(\Phi_{uv}\) proves \(p=m/2\) in the first direction.
Approximation gives the identity in \(L^1\) since the cumulative Grams converge uniformly in operator norm and the rows converge in \(L^2\).
Transposition proves the other identity.
Thus the one-direction equation is
\begin{equation}\label{eq:12}
  i a_t+a''-p'a=0.
\end{equation}
Changing the other line by a fixed unitary does not change \(p\).

\subsection{A moving frame on the line}\label{sec:1.6}

Solve
\[
  R'=-\tfrac12 D a^* a R,\qquad R(-\infty)=I,\qquad f=aR.
\]
The coefficient is integrable in operator norm.
Iteration of the integral equation is bounded termwise by the exponential series, and the inverse solves the equation obtained by differentiating \(R^{-1}R=I\).
The identity \(D'=-Da^*aD\) shows by uniqueness that \(RR^*=D\).
In particular
\[
  p=ff^*,\qquad F=f^* f,\qquad R'=-RF/2,\qquad
   (R^{-1})'=FR^{-1}/2.
\]
Conversely given \(f\), solve \(R'=-RF/2\) and put \(a=fR^{-1}\).
Then \(((RR^*)^{-1})'=a^*a\), proving exact inversion.
Denote \(a\mapsto f\) by \(G\).
We will use
\begin{equation}\label{eq:13}
  \begin{gathered}
   \|f\|_2\le\|a\|_2,\qquad \|a\|_2\le e^{\|f\|_2^2/2}\|f\|_2,\qquad
   G^{-1}f=a,\quad T_f a=f,\\
   (T_f b)(x)=b(x)-\tfrac12\int_{y<x} f(x)f(y)^* b(y)\,dy .
   \end{gathered}
\end{equation}
The last identity follows by integrating \((R^{-1})'=f^*a/2\).
The scalar integral operator \(T_f-I\) has Hilbert--Schmidt norm at most \(\|f\|_2^2/2\).

The series and their termwise derivatives, or the integral equation for variations, give real smoothness of \(G,G^{-1}\) on \(L^2\) with derivatives bounded on balls.
For example \(a\mapsto a^*a\) is quadratic into \(L^1\) of operators, inversion of \(I+A\) is smooth with inverse norm at most one, and variation of the linear integral equation is solved with the same exponential bound.
Both maps commute with translations, arbitrary scalar phase functions, line dilations \(c^{1/2}f(cx)\) for \(c>0\), and constant unitaries on the component space.
The orbit argument of Section~\ref{sec:1.5} applies again.

We derive the equation in this frame for regular finite-dimensional data, taking a time derivative in the direction \eqref{eq:12}. Set
\[
  L=R^{-1} iR_t,\qquad J=f^*f'-f'^*f.
\]
Since \(iA_t=a'^*a-a^*a'\), differentiating \(RR^*=D\) gives \(L-L^*=J\).
Write \(L=J/2+H\) with \(H=H^*\).
Differentiation of \(f=aR\) gives
\[
  i f_t+f''=p'f+fL-f'F-p^2 f/4-fF'/2=fH-p^2 f/4.
\]
For example the terms containing \(f'\) cancel because \(f(J-F')/2=-ff'^*f\). Compatibility of the two derivatives of \(R\) gives
\[
  L'=[F,L]/2-iF_t/2,\qquad iF_t=-J'+[F,H],\qquad
   H'=[F,J]/4=(pF'-p'F)/4 .
\]
The time-independent normalization \(R(-\infty)=I\) implies \(H(-\infty)=0\), since \(R_t\) and \(J\) vanish there for these data.
Integrating the last identity gives
\[
  H=\tfrac14 pF-\tfrac12\int_{-\infty}^x p'(y)F(y)\,dy .
\]
The local term cancels because \(fF=pf\). The equation in the moving frame is
\begin{equation}\label{eq:14}
  i f_t+f''+\mathcal{N}(f)=0,\qquad
   \mathcal{N}(f)(x)=\tfrac12 f(x)\int_{-\infty}^x p'(y)F(y)\,dy .
\end{equation}
For a one-dimensional component space this is \(i f_t+f''+|f|^4 f/4=0\).
In higher dimension replacing the integral by \(p^2 I/2\) would generally be incorrect.
The calculation is a differential identity of invertible maps, hence works in reverse.
It extends at \(H^2\) by finite-dimensional approximation, using the \(L^1\) bound on \(p'F\) on \(H^1\) balls.

\section{Estimates on a line}\label{sec:2}

The constants in this section are independent of the number of components.
Put \(U_1(t)=e^{it\partial_x^2}\), and, on a time interval \(I\) with initial endpoint \(s\), use the norm
\[
  \|w\|_Y=\|w(s)\|_2+\| (i\partial_t+\partial_x^2)w\|_{L^1_I L^2_x}.
\]
The space \(Y=Y(I)\) consists of free evolutions plus Duhamel integrals of \(L^1 L^2\) sources.
It is a Banach space and embeds into \(C_b L^2\).
Reverse time intervals use the same definition.

\subsection{Linear and bilinear bounds}\label{sec:2.1}

We use
\begin{equation}\label{eq:15}
  \begin{aligned}
   \|w\|_{L^4_I L^\infty_x}+\|w\|_{L^6_{I,x}}&\lesssim\|w\|_Y,\\
   \||D_x|^{1/2} B(w,z)\|_{L^2_{I,x}}&\lesssim\|w\|_Y\|z\|_Y ,
   \end{aligned}
\end{equation}
where \(B\) is a fixed bounded sesquilinear pairing into a Hilbert space with norm at most one.
In particular both scalar contractions and rank-one tensors with the Hilbert--Schmidt norm qualify.

For the spatial supremum norm the one-dimensional Gaussian kernel has modulus \((4\pi|t|)^{-1/2}\).
Applying the kernel bound to the squared \(L^2\) norm of \(\int U_1(-t)b(t)\,dt\) reduces the dual estimate to convolution by \(|t|^{-1/2}\) from \(L^{4/3}\) to \(L^4\).
For clarity, split the convolution at radius \(r\).
The inner dyadic annuli give \(C r^{1/2}\mathsf{M} b\) and the outside gives \(C r^{-1/4}\|b\|_{4/3}\), acting on the scalar spatial \(L^1\) norm.
Balancing and using the maximal inequality gives the claim.

Here \(\mathsf{M}\) is the centered interval maximal function.
Its weak \(L^1\) bound follows by covering a compact subset of the level set by finitely many witnessing intervals and greedily selecting disjoint intervals in decreasing length, whose triples cover the subset.
Applying this to \(b\mathbf{1}_{\{|b|>\lambda/2\}}\) and integrating the level bound against \(r_0\lambda^{r_0-1}\) gives strong \(L^{r_0}\) for \(r_0>1\).
Duality on test functions, followed by approximation, gives the first norm.
Interpolation with \(L^\infty L^2\) gives the second.

For the bilinear bound on free waves, the spacetime Fourier change of variables is
\[
  (\xi,\eta)\longmapsto(\xi-\eta,-\xi^2+\eta^2).
\]
It is one-to-one off the diagonal with absolute Jacobian \(2|\xi-\eta|\).
The square of the half derivative cancels this denominator in Plancherel.
The numerator is bounded by \(|\widehat w_0(\xi)|^2|\widehat z_0(\eta)|^2\).
One can first test the Fourier identity off the diagonal, then use the change of variables on the full integral since the diagonal has measure zero.
Minkowski's inequality applied to the free pieces in each Duhamel formula gives \eqref{eq:15}.
Their individual time cuts intersect in an interval and the derivative acts only in space.

\subsection{The indefinite integral}\label{sec:2.2}

\begin{lemma}[Primitive estimate]
For a Schwartz scalar \(b\) and a Schwartz Hilbert-valued function \(c\) on a line write
\(B_0(b,c)=\int_{-\infty}^x b' c\).
There is a decomposition \(B_0=B_{\mathrm{sep}}+B_{\mathrm{cmp}}\) with
\begin{equation}\label{eq:16}
  \|B_{\mathrm{sep}}\|_2\lesssim\|b\|_4\|c\|_4,\qquad
   \|B_{\mathrm{cmp}}\|_\infty\lesssim
        \||D|^{1/2}b\|_2\||D|^{1/2}c\|_2.
\end{equation}
\end{lemma}
\begin{proof}
The frequency separation matters because the lower primitive need not decay at the upper end of the line.

Let \(b_j,c_j\) be the projections to \(2^{j-1}\le|\xi|\le2^{j+1}\) given by differences of dilates of a smooth cutoff equal to one near zero.
Although each band has zero mean, \(b'_j c_k\) need not when \(|j-k|\le4\).
In this range the primitive is bounded by \(\|b'_j\|_2\|c_k\|_2\); summation by Cauchy--Schwarz and Plancherel gives the second bound.

When \(k\le j-5\), first sum the low factors into \(c_{\le j-5}\).
The product \(b'_j c_{\le j-5}\) also has zero mean, since its frequencies are comparable with \(2^j\).
Hence the lower primitive agrees with the inverse derivative on this annulus, with no additive constant and with \(L^2\) bound \(C2^{-j}\).
Squared summation by finite overlap is bounded by
\[
  C\int\sum_j |2^{-j}b'_j|^2(\mathsf{M} |c|)^2 .
\]
For \(j\le k-5\), sum the derivatives at low frequencies first and use \(2^{-k}|b'_{\le k-5}|\lesssim\mathsf{M} |b|\), giving the same estimate with the square function of \(c_k\).
The maximal bounds follow by splitting the rescaled Schwartz kernels into annuli.

For completeness the square functions used here map \(L^4\) into \(L^4\).
A finite signed sum of the smooth annular multipliers, including the factors \(2^{-j}i\xi\) when present, is uniformly bounded on \(L^2\) by finite overlap.
Its kernel has \(|K'(x)|\lesssim |x|^{-2}\) by summing \(C2^{2j}(1+2^j|x|)^{-3}\).

To obtain weak \(L^1\), take maximal dyadic intervals with average input norm above \(\lambda\).
Their total length is at most \(\|b\|_1/\lambda\).
Replacing the input there by its vector average gives a function of squared \(L^2\) norm at most \(2\lambda\|b\|_1\), by dyadic differentiation.
The remainders have mean zero and total \(L^1\) norm at most \(2\|b\|_1\).
Outside the tripled intervals, subtraction of the kernel at each center and the derivative bound give an integrated norm at most \(C\) times that sum.
This proves the weak bound.

Splitting the original input at height \(\lambda\), using weak \(L^1\) on the large part and the squared \(L^2\) bound on the small part, then integrating the distribution function gives strong \(L^{4/3}\) (the two powers integrated in \(\lambda\) are \(-2/3\) below the input height and \(-5/3\) above).
Duality gives \(L^4\).
Averaging fourth powers over independent signs dominates the squared sum of squares by Jensen's inequality.
This proves the asserted square function bounds, hence \eqref{eq:16} by H\"older.

Finite frequency truncations converge for Schwartz inputs, also in the original primitive by \(L^2\) convergence of \(b',c\).
The estimates define the extension by completion.
\end{proof}

For \(b=B(w_1,w_2)\), \(c=B(w_3,w_4)\) with the corresponding scalar and tensor pairings and exterior factor \(w_5\), the separated part in \(L^1_t L^2_x\) after multiplication is bounded by
\[
  C\|w_5\|_{L^4 L^\infty}\prod_{i=1}^4\|w_i\|_{L^{16/3} L^8}.
\]
The mixed norm interpolates between \(L^4 L^\infty\) and \(L^\infty L^2\) with weights \(3/4,1/4\).
For the comparable part the bound is
\begin{equation}\label{eq:17}
  C\|w_5\|_{L^\infty L^2}
         \||D|^{1/2}b\|_{L^2_{t,x}}\||D|^{1/2}c\|_{L^2_{t,x}}.
\end{equation}
In particular \(\mathcal{N}\) is a continuous real quintic polynomial \(Y\to L^1 L^2\).

\subsection{Local existence}\label{sec:2.3}

Fix a free orbit with given data.
On a sufficiently short interval its \(L^4 L^\infty\) norm and both half-derivative norms of its self-products are arbitrarily small by \eqref{eq:15} and absolute continuity.
On a \(Y\)-ball of radius \(\delta\) about that orbit these small quantities increase by at most \(C_R(\delta+\delta^2)\), for data norm at most \(R\).

For differences of quintics replace one factor at a time.
In \eqref{eq:17} at least one unchanged pair is small, even if a factor of the other pair is the difference.
In the separated bound there are at least four unchanged small mixed norms.
Thus the Duhamel map is a contraction, first choosing a small ball depending on \(R\), then making the source at the free center smaller than half its radius.

This also works on a neighborhood of the data.
The contraction and inversion of the linearization by its geometric series give smooth dependence into \(Y\).
Local uniqueness on all of \(Y\) follows by subdivision using the same small quantities of the two solutions.
Small \(L^2\) data give a contraction on the whole line by \eqref{eq:15}--\eqref{eq:17}.

For data bounded in \(H^1_x\), the local time can be chosen uniformly.
Indeed the free \(H^1\) bound controls the spatial supremum and the \(H^1\) norm of both products, so the required quantities on an interval of length \(\ell\) are \(O_R(\ell^{1/4}+\ell^{1/2})\).

Translations and the chain rule give persistence of integer Sobolev regularity.
Finite-dimensional Schwartz solutions of \eqref{eq:14} remain Schwartz locally.
For weights, the equation is Galilean covariant since \(p,F\) are unchanged by scalar phases and the primitive translates.
Differentiating the Galilean identity together with translations gives the weighted orbit argument from Section~\ref{sec:1.5}.
For a solution in \(Y\) the translated and boosted functions solve the integral equation by approximation in \(Y\), since those transformations preserve the source norm.

\section{Returning to two dimensions}\label{sec:3}

Write \(A_u(t)\) for the flow of \eqref{eq:12} obtained by applying \(G\), evolving \eqref{eq:14} in \(u\), and undoing \(G\).
Let \(A_v(t)\) be the corresponding flow on the transposed kernel.
These act on kernels in \(L^2\) and are smooth local maps.
They commute in the following precise sense.

\paragraph{The two times.} For a finite sum in orthogonal form \(h_0=\sum_{j=1}^d \sigma_j e_j(u)b_j(v)\) with positive singular values and both families orthonormal and Schwartz, \eqref{eq:12} preserves every inner product of its component functions.
This follows by integration by parts since \(p'\) is a common real potential.
Thus
\[
  A_u(t)h_0=\sum_j \sigma_j e_j(t)b_j,\qquad
   A_v(r)h_0=\sum_j \sigma_j e_j b_j(r),
\]
where each evolved family is still orthonormal.
The choice of an orthonormal family on the inactive line does not affect the active equations, by unitary covariance.
Consequently the two orders give exactly
\begin{equation}\label{eq:18}
  h(t,r)=\sum_j \sigma_j e_j(t)b_j(r) .
\end{equation}
This holds throughout the rectangle of the two individual lifetimes.
At equal times the equation for \(h\) is \eqref{eq:10} and \(q=\mathcal{D} h\) solves \eqref{eq:C}.
The same calculation with just \(t\) active gives \(i q_t+q_{uu}+(\partial_u J_v\rho)q=0\), using the single term in Section~\ref{sec:1.2}.

For general data, on sufficiently short compact time intervals all compositions exist on a common data neighborhood by continuity and the local theory.
The identities, including the local group law for equal times, pass by density.
Longer times are obtained by restarting.

More explicitly, a full compact subrectangle of the two individual lifetimes is available by first evolving each direction separately from \(h_0\).
The solution on either axis preserves the inactive Gram operator by approximation in Hilbert--Schmidt norm.

To see directly that no issue of extending an infinite orthonormal family to a unitary arises, evolve the coefficient rows \((\sigma_j e_j)\) and \((\sigma_j b_j)\) on the fixed index space \(\ell^2\).
Equations \eqref{eq:11}--\eqref{eq:14} commute with isometric embeddings into a larger component space, by the formulas or finite truncation.
The evolved components divided by their \(\sigma_j\) are orthonormal by continuity.
Substitution into the sum \eqref{eq:18} converges uniformly in \(L^2\), its squared tail being \(\sum_{j>d}\sigma_j^2\).
The formulas for the two compositions follow by embedding.

The individual flows can likewise be restarted from the current coefficient rows.
In particular all singular values of \(h\) are invariants.
Each coefficient row in \eqref{eq:18} has squared norm \(\sum_j\sigma_j^2\).
After the moving-frame change of variables the mass identity is
\begin{equation}\label{eq:19}
  M(q)/2=\sum_j\log(1+\sigma_j^2)=\|G_u h\|_2^2
                       =\|G_v h\|_2^2,
\end{equation}
by the finite-rank determinant identity preceding \eqref{eq:5}, truncation, and \eqref{eq:11}.
This proves mass conservation without using energy.

Denote the resulting local group on the original data by \(\mathscr{S}(t)\).
The solution map into \(C(I;L^2)\) is smooth over the reals near each datum whose lifetime contains the compact interval \(I\).
For composition with a time-dependent argument this follows by covering its compact orbit by finitely many local charts and using the uniform derivative bounds from the contraction on smaller neighborhoods.
A bounded \(H^1\) norm gives a common existence time by Section~\ref{sec:2.3}, \eqref{eq:8}, the chain rule for translations and the separate lifetimes.
Small \(L^2\) data give global solutions by \eqref{eq:8}, \eqref{eq:13} and Section~\ref{sec:2.3}.

\paragraph{A local spacetime estimate.}

Row estimates alone could miss concentration along a diagonal.
To obtain a spacetime bound on the plane we apply both frame operators to the same kernel.
Work first with \eqref{eq:18} and either a short interval containing zero or a whole small-data half-line.
Let \(f(t)\) and \(g(t)\) be the independent solutions of \eqref{eq:14} in the two coefficient spaces, starting from the two coefficient rows after \(G\).
Then \(T_f\) on the \(u\) line and \(T_g\) on the \(v\) line act on different variables.
Define
\[
  k(t)=T_f T_g h(t,t).
\]
Holding \(r\) fixed, \(T_{f(t)} h(t,r)=\sum_j f_j(t,u)b_j(r,v)\).
Analogously holding \(t\) fixed, \(T_{g(r)} h(t,r)=\sum_j e_j(t,u)g_j(r,v)\).
Differentiate on the diagonal in the two independent times to get
\begin{equation}\label{eq:20}
  \begin{aligned}
   \|(i\partial_t+\Delta)k(t)\|_2
   &\le (1+\|g\|_2^2/2)\|\mathcal{N}(f)(t)\|_2\\
   &\quad+(1+\|f\|_2^2/2)\|\mathcal{N}(g)(t)\|_2.
  \end{aligned}
\end{equation}
Indeed \(i\partial_t+\partial_u^2\) acting on \(T_{f(t)}h(t,r)\) replaces \(f_j\) by \(-\mathcal{N}(f)_j\).
The operator \(T_{g(r)}\) commutes with this differentiation.
Orthonormality of the \(b_j(r)\) and \eqref{eq:13} give the first term.
The \(r,v\) calculation gives the second.
This calculation never requires a bound on inverse singular values.

For free waves \(U(t)=e^{it\Delta}\) on the plane, \(\|U(t)z\|_{L^4_{t,X}}\lesssim\|z\|_2\).
Indeed the Fourier transform of the square is the pushforward of \(\widehat z(\xi)\widehat z(\eta)\) by \((\xi+\eta,-|\xi|^2-|\eta|^2)\), up to constants.
With sum and difference divided by \(\sqrt{2}\) as orthogonal coordinates, the remaining radial measure is \(r\,dr=d(r^2)/2\) in two dimensions.
Thus the pushforward of Lebesgue measure has bounded density, and Cauchy--Schwarz on the circles and Plancherel give the estimate.
Minkowski gives the \(L^1 L^2\) source estimate for \eqref{eq:20}.

Put \(a=a_{h(t,t)}, b=b_{h(t,t)}\) as in \eqref{eq:3}.
The row and its frame differ by right multiplication by \(R\), with \(\|R\|\le1\) and \(\|R^{-1}\|\le e^{M/4}\) by \eqref{eq:13} and \eqref{eq:19}. Thus
\[
 |f(t,u)|\le a(u)\le e^{M/4}|f(t,u)|,\qquad
 |g(t,v)|\le b(v)\le e^{M/4}|g(t,v)|.
\]
The integral kernels of \(I-T_f,I-T_g\) are bounded in modulus by \(a(u)a(s)/2,b(v)b(y)/2\), respectively.
Expanding their product and using Cauchy--Schwarz shows
\begin{equation}\label{eq:21}
  |q-\sqrt{2} k|\le C_M ab,\qquad
   \|ab\|_{L^4_{t,u,v}}^4
   \le \sup_t(\|a\|_2\|b\|_2)\,
             \|a\|_{L^6_{t,u}}^3\|b\|_{L^6_{t,v}}^3.
\end{equation}
For the first inequality use \eqref{eq:3}, and for the second use \(\int a^4\le\|a\|_2\|a\|_6^3\) and time Cauchy--Schwarz.

Equations \eqref{eq:15}, \eqref{eq:17}, \eqref{eq:20}, \eqref{eq:21} give a finite bound uniform for finite-rank approximations on a sufficiently short common interval, since the independent \(Y\) norms there are bounded uniformly by the contraction on the original Hilbert spaces.
The same holds globally for small data.
Convergence in \(C_t L^2\) and Fatou pass the bound to all data.
A finite cover proves local \(L^4\) throughout any lifetime.

\section{Regularity, approximation and uniqueness}\label{sec:4}

Translations commute with \(\mathscr{S}\), first for finite-rank smooth kernel data and then by continuity.
So do the Galilean transformations, in the form
\begin{equation}\label{eq:22}
  \mathscr{S}(t)(e^{iX\cdot\xi}q_0)
         =e^{iX\cdot\xi-it|\xi|^2}(\mathscr{S}(t)q_0)(X-2t\xi).
\end{equation}
This holds for \eqref{eq:12} by translation of \(p\) and phase covariance of \(G,\mathcal{D}\).
Differentiating the translation and modulation orbits proves persistence and continuous dependence in \(H^k,\Sigma\) and Schwartz space, as in Section~\ref{sec:1.5}.
For weights in \(\Sigma\) the derivative of the translation in \eqref{eq:22} is controlled by the \(H^1\) derivative.

Approximation by \(\mathcal{D}\) of finite sums of Schwartz products is available in these topologies.
One can first approximate \(\mathcal{B} q_0\) by compactly supported smooth kernels and then use smooth product cutoffs times finite Fourier sums on a larger box, with convergence of every required derivative.
The weighted claims follow first for the dense family and then by the chain rule.

The \(H^2\) flow solves \eqref{eq:C} in \(C_t L^2\) after taking the time derivative, by passing the time integral of the vector field to the limit.
The \(H^1\) flow solves \eqref{eq:C} distributionally by Section~\ref{sec:1.1}.

\begin{definition}
A \emph{strong approximation solution} on an interval is a continuous \(L^2\) curve which, on every compact subinterval, is the uniform \(L^2\) limit of functions \(w_j\in C_t H^2\cap C_t^1 L^2\) satisfying
\[
  e_j=i\partial_t w_j+\Delta w_j+N(w_j)\longrightarrow0
                    \quad\text{in }L^1_tL^2_X .
\]
\end{definition}

Exact smooth approximants suffice for existence.
To prove stability, fix a short interval and regular \(w\) in a local neighborhood where the flow and its first derivative are bounded for the necessary small time differences.
Differentiating \(\mathscr{S}(t-r)w(r)\) in \(r\) using the group law gives
\begin{equation}\label{eq:23}
  \|w(t)-\mathscr{S}(t-s)w(s)\|_2
     \le C\int_{\min(s,t)}^{\max(s,t)}
                \|i w_r+\Delta w+N(w)\|_2\,dr .
\end{equation}
Indeed the derivative is \(D\mathscr{S}(t-r)|_{w(r)}[-i e(r)]\), by comparing \(w(r+\delta)\) to \(\mathscr{S}(\delta)w(r)\).
The constant depends on the local neighborhood.
A continuous limiting curve lies locally in such neighborhoods together with its sufficiently close approximants.
Thus every strong approximation solution agrees locally with the flow, proving uniqueness by continuation.
The rough product is specified through this limiting equation in distributions.
No arbitrary multiplication of distributions is used.

If \(q\in C H^1\) solves \eqref{eq:C} distributionally, its spatial mollifications \(w=\varphi_\epsilon*q\) satisfy the regularity above and have residual \(N(\varphi_\epsilon*q)-\varphi_\epsilon*N(q)\to0\) in \(C L^2\) on compact intervals by Section~\ref{sec:1.1} and compactness of the time image.
This proves unconditional uniqueness in \(C H^1\).

A finite maximal endpoint for \(H^1\) data forces \(\|\nabla q(t)\|_2\to\infty\), since bounded norms along a sequence would allow a common restart time.
A strong \(L^2\) trace there is also impossible, by local existence near that trace, reversibility and persistence of regularity.
These conclusions use no coercivity.

\section{Conservation laws and conformal symmetry}\label{sec:5}

\subsection{\texorpdfstring{T\kern0.04em races}{Traces} and the Hamiltonian}\label{sec:5.1}

On Schwartz densities the first centered potential tends to \(\pm m'(u)/2\) at \(v\to\pm\infty\), and the second to \(\pm n'(v)/2\) at \(u\to\pm\infty\).
For Schwartz tests \(b,c\), Fubini with the kernel \(\operatorname{sgn}(v-y)/2\) gives \(J_v^*=-J_v\) in the pairing.
The derivative in \(u\) is skew and commutes with \(J_v\).
Hence \(S^*=S\) in the test-function pairing, with no assertion that \(S\) is bounded on \(L^2\).
The integration by parts in \(u\) has a decaying test factor.
Equivalently each one-sided discrepancy is exactly canceled by half the derivative of the marginal from each argument.
Differentiating the two density slots gives
\begin{equation}\label{eq:24}
  dE(q)[h]=\operatorname{Re}\int\overline{(-\Delta q-(S\rho)q)}\,h.
\end{equation}
At \(H^1\) the Laplacian is paired weakly, using Section~\ref{sec:1.1}.

Put \(V=S\rho\), \(j_i=\operatorname{Im}(\bar q\,\partial_i q)\), \(\Pi_i=\int j_i\).
For Schwartz solutions direct differentiation gives
\[
  \rho_t=-2\operatorname{div}j,\qquad
   \partial_t j_i=\operatorname{Re}(\bar q\,\partial_i\Delta q-
                           \Delta\bar q\,\partial_i q)+\rho\,\partial_i V .
\]
Consequently
\[
  M'=-2\int\operatorname{div}j=0,\qquad
   E'=\operatorname{Re}\int\overline{iq_t}q_t=0,\qquad
   \Pi_i'=\int\rho S\partial_i\rho=-\int(\partial_i\rho)S\rho=0.
\]
Indeed \(\int\rho S\partial_i\rho=\int(\partial_i\rho)S\rho\) by symmetry, so the force integral equals its negative.
The free terms integrate to zero by parts.
For \(\mathcal{V}\) we get
\begin{equation}\label{eq:25}
  \mathcal{V}'=4\int X\cdot j,\quad
   \mathcal{V}''=8K+4\int\rho\,X\cdot\nabla S\rho
                =8K-4P=16E(q_0).
\end{equation}
Indeed the free force tested against \(X_i\) integrates to \(2\int|\partial_i q|^2\) by two integrations by parts.
Positive simultaneous dilations commute with \(S\) on densities by change of variables, hence \([X\cdot\nabla,S]=0\).
The two terms in \(\int X\cdot\nabla(\rho S\rho)=-2P\) coincide.
In particular no marginal correction survives.
The integrated identities pass to \(H^1\) for energy and momentum, and to \(\Sigma\) for the variance by Section~\ref{sec:4}.
The limiting variance is an exact quadratic polynomial on the lifetime, so the second derivative itself is justified.

\subsection{Directional laws}\label{sec:5.2}

Let \(P_u=\int\rho\,\partial_u J_v\rho\), \(E_u=K_u/2-P_u/4\), \(K_u=\int|q_u|^2\), with analogous definitions on the \(v\)-line.
Then \(E=E_u+E_v\).
Along the single-direction Hamiltonian flow of Section~\ref{sec:3}, \(E_u\) is conserved by \eqref{eq:24} in that direction.
There is also an explicit formula in terms of \(f=G_u h\),
\begin{equation}\label{eq:26}
  E_u=\int \left(|f'|^2-\frac{p^3}{12}\right)\,du,\qquad
                \int j_u\,dv=2\operatorname{Im}(f'f^*).
\end{equation}
To check it, put \(b=J_v\rho\).
Then \(\int \rho b^2\,dv=m^3/12\) by integration against the row cumulative distribution, and \(P_u=-2\operatorname{Re}\int b\bar q q_u\).
Use the factorization of Section~\ref{sec:1.2} with a column \(b_{\mathrm{col}}\) of orthonormal functions.
The row map \(d\mapsto d(I+CA)^{-1}b_{\mathrm{col}}(v)\) has output of squared norm \(d(I+A)^{-1}d^*\).
Indeed, integrating \(D_v\) in \eqref{eq:1} gives \(D(+\infty)-D(-\infty)=(I+A)^{-1}\) since \(C(+\infty)=I\).
The row \(q_u+bq/2\) is \(\sqrt{2}\) times this map applied to \(a'-pa/2\), because \(I_v\rho=2\Phi_u\).
Thus
\[
  \int |q_u+bq/2|^2\,dv=2|(a'-pa/2)R|^2=2|f'|^2.
\]
Polarization against the row of \(q\) gives the current.
Expansion gives \eqref{eq:26} with \(m=2p\).
Density proves the general formula.
The inactive evolution changes the component basis isometrically, so preserves \eqref{eq:26}.
Both directional energies are therefore individually conserved under \eqref{eq:C}.
The directional second moments \(\mathcal{V}_u=\int u^2\rho\) and \(\mathcal{V}_v=\int v^2\rho\) satisfy
\begin{equation}\label{eq:27}
  \mathcal{V}_u''=16 E_u,\qquad \mathcal{V}_v''=16 E_v .
\end{equation}
For instance, under \(u\mapsto c u\) on densities, \(\partial_u J_v\) picks up \(c\), \(\partial_v J_u\) picks up \(c^{-1}\).
If \(L=u\partial_u\), then \([L,S]=-\partial_u J_v+\partial_v J_u\).
Pairing with \(\rho\) as in \eqref{eq:25} gives \(\int\rho L S\rho=-P_u\).
This also proves \eqref{eq:27} directly.

\subsection{Conformal symmetry}\label{sec:5.3}

For \(t\ne0\) on either branch,
\begin{equation}\label{eq:28}
  \mathcal{C} q(t,X)= |t|^{-1}e^{i|X|^2/(4t)}q(-1/t,X/t).
\end{equation}
Writing \(\theta=|X|^2/(4t),\ Y=X/t,\ \tau=-1/t\), we have \(\tau'=t^{-2}\), \(Y_t=-Y/t\), \(\Delta\theta=1/t\), \(\theta_t+|\nabla\theta|^2=0\).
Product differentiation gives
\[
  (i\partial_t+\Delta)\mathcal{C}q
   =|t|^{-1}t^{-2}e^{i\theta}(i\partial_\tau+\Delta_Y)q.
\]
For \(c>0\) the symmetry \(q_c(t,X)=c q(c^2t,cX)\) leaves \(M\) fixed and multiplies \(K,P,E\) by \(c^2\) at corresponding times.
The factor in \(S\) from the integration cancels that from the transverse derivative.
The sign change of each oriented primitive for negative \(t\) is canceled by the corresponding derivative.
Thus the potential is exactly \(t^{-2}S\rho(\tau,Y)\).
One can equivalently use \(1/t\) in the amplitude or \(X/|t|\) in the argument.

Passing smooth solutions to the limit on compact intervals away from zero uses the spatial \(L^2\) isometry and Section~\ref{sec:4}.
The identity
\[
  \|(X+2it\nabla)q\|_2^2-2t^2P=\mathcal{V}-t\mathcal{V}'+8t^2 E
                               =\mathcal{V}(0)
\]
is a consequence of \eqref{eq:25}.

For a single direction in the two-time solution of Section~\ref{sec:3} the transformation is \(a(t,x)\mapsto |t|^{-1/2}e^{ix^2/(4t)}a(-1/t,x/|t|)\).
Indeed \(p\) scales with the density and \(p'\) with its derivative.
The positive spatial scale keeps the order in \eqref{eq:11}.
In original variables one can apply this rule to one active parameter of the two-time solution, hold the other parameter fixed, and then restrict to the diagonal.
This follows either from \eqref{eq:18} and covariance of \(\mathcal{D}\) under positive separate unitary dilations by \eqref{eq:2}, or directly from the single-direction equation.
Merely rescaling one coordinate of an arbitrary one-time solution and replacing its only time parameter by \(-1/t\) would incorrectly change the second time parameter as well.

\section{The sharp inequality and its equality cases}\label{sec:6}

\paragraph{The row square.} We separate the change in the norm of the physical row \(q(u,\cdot)\) from the change in its shape.
In this section \(F=I_v\rho\) is its scalar cumulative mass. Write \(a=\sqrt m=\|q(u,\cdot)\|_2\), \(b=F-m/2\), and
\[
  r=q_u-(a'/a)q,\qquad K_u=\|q_u\|_2^2,\qquad P_1=\int\rho\,\partial_u F .
\]
Here \(P_1=P_u\) since \(\int m m'=0\).
Ratios on zero rows are taken as zero.
The norm of a one-dimensional Hilbert-valued \(H^1\) function belongs to \(H^1\), by the reverse triangle inequality and difference quotients.
Differentiating \(a^2\) where \(a>0\) gives
\[
  \|r\|_2^2=K_u-\|a'\|_2^2,\quad
   \int \rho b\,dv=0,\quad \int \rho b^2\,dv=m^3/12 .
\]
The last two identities integrate polynomials in \(F\) against \(dF=\rho\,dv\).
Integration by parts in \(u\) and \(\int m m'=0\) now give
\[
  P_1=-2\operatorname{Re}\int\bar r\,bq .
\]
For any real \(k\) this yields an exact completion of squares,
\begin{equation}\label{eq:29}
  K_u-kP_1=\|r+k bq\|_2^2+\|a'\|_2^2-\frac{k^2}{12}\int m^3 .
\end{equation}

The last two terms in \eqref{eq:29} call for Weinstein's sharp interpolation inequality on the line~\cite{Weinstein}.
For \(M>0\) it reduces to the Dirichlet inequality in mass coordinates.
On each component \(J\) of \(\{m>0\}\) change to the mass variable \(s=M^{-1}\int_{-\infty}^u m\), and set \(w(s)=m(u)\).
Its image interval \(J_s\) has length at most one.
On it
\[
  \int_{J_s}w^2\,ds=\frac{1}{M}\int_J m^3,\qquad
   \int_{J_s}|w'|^2\,ds=4M\int_J |a'|^2.
\]
Continuity and decay of \(a\in H^1(\mathbb{R})\) give zero endpoint values of \(w\).
The Dirichlet inequality on an interval of length \(d\) is \(\int|w'|^2\ge(\pi/d)^2\int w^2\), with equality only in the first sine mode, by sine expansion.
Summation gives
\begin{equation}\label{eq:30}
  \|a'\|_2^2\ge \frac{\pi^2}{4M^2}\int m^3 .
\end{equation}
Equality requires just one positive component of full mass, with \(w=c\sin(\pi s)\), \(c>0\).
Integrating \(s'=w/M\) shows that this component is the full real line and
\begin{equation}\label{eq:31}
  s(u)=\tfrac2\pi\arctan e^{\alpha(u-u_0)},\qquad
   m(u)=\frac{M\alpha}{\pi}\sech(\alpha(u-u_0)),
   \quad \alpha>0.
\end{equation}
These calculations also apply to nonsmooth \(H^1\) data by absolute continuity on compact subintervals of the positive set.
The zero set contributes nothing to \(\int|a'|^2\) almost everywhere.

Taking \(k=\pm\pi\sqrt{3}/M\) in \eqref{eq:29} makes its last two terms nonnegative.
Adding the identical column argument proves \(|P|\le MK/(\pi\sqrt{3})\), including \(q=0\).

\paragraph{Reconstructing the density.} For a nonzero function attaining upper equality \(P=MK/(\pi\sqrt{3})\), both marginals must have form \eqref{eq:31}, with independent translations and positive widths.
Write \(z(v)=M^{-1}\int_{-\infty}^v n\) and set \(\lambda=\pi\sqrt{3}\).
The vanishing row square in \eqref{eq:29} reads
\begin{equation}\label{eq:32}
  {q_u}=\left(\frac{m'}{2m}-\frac{\lambda}{M}(F-m/2)\right)q.
\end{equation}
Consequently \(C=F/m\) satisfies \(C_s=\lambda C(1-C)\).
Indeed differentiating \(\rho/m\) and integrating up to \(v\) gives this identity.
Also \(\int_0^1 C(s,v)\,ds=z(v)\).
The logistic equation gives
\[
  C=\frac{e^{\lambda s}c(v)}{1+(e^{\lambda s}-1)c(v)},\qquad
   c(v)=\frac{e^{\lambda z(v)}-1}{e^\lambda-1}.
\]
Here the integral condition determines \(c\), including the constant solutions by continuity.
Integrating once more shows that the joint cumulative mass is
\begin{equation}\label{eq:33}
  H_\lambda=1+\frac{(e^{\lambda s}-1)(e^{\lambda z}-1)}{e^\lambda-1},
   \qquad
   \int_{-\infty}^u\int_{-\infty}^v\rho(w,y)\,dy\,dw
       =\frac{M}{\lambda}\log H_\lambda .
\end{equation}
In particular the density is
\[
  \rho(u,v)=\frac{\lambda}{M}
   \frac{m(u)n(v)e^{\lambda(s+z)}}{(e^\lambda-1)H_\lambda^2}>0.
\]
The column square gives the analogue of \eqref{eq:32}.
Both derivatives of \(q/\sqrt{\rho}\) vanish locally in distributions, so the phase is constant.
Conversely the positive square root of this density, with constant phase, satisfies both vanishing squares by symmetry and the logistic calculation.
It is Schwartz.
Reflecting just one coordinate reverses the sign of the centered operator, giving all lower equality cases by reflection.

\paragraph{\texorpdfstring{F\kern0.04em requency}{Frequency} and collapse.} It follows that \(E\ge (1-M/M_c)K/2\) with sharp \(M_c=2\pi\sqrt{3}\).
At this mass denote an upper optimizer by \(Q\).
Differentiating the nonnegative functional \(E-(1-M/M_c)K/2\) at \(Q\) gives
\[
  -\Delta Q+\omega Q-(S|Q|^2)Q=0,\qquad
   \omega=K(Q)/M_c>0 .
\]
One can also recover the frequency pointwise.
For \(Q\), \eqref{eq:32} gives \(Q_u/Q=a'/a-b/2\) and \(b_u=2(a'/a)b+(m^2/4-b^2)/2\).
Hence
\[
  \frac{Q_{uu}}{Q}+b_u=\frac{a''}{a}+\frac{m^2}{16}
   =\frac{\alpha^2}{4}.
\]
The last equality uses \eqref{eq:31} and \(M_c^2=12\pi^2\).
Since \(b_u\) is the centered row potential, the column computation gives \(\omega=(\alpha^2+\beta^2)/4\) for inverse widths \(\alpha,\beta\).

In particular \(e^{i\omega t}Q\) solves \eqref{eq:C}.
At zero frequency, testing the stationary equation against \(Q\) would give \(K=P\), contradicting \(P=2K>0\).
With \(Q\) centered at the origin,
\begin{equation}\label{eq:34}
  |t-T|^{-1}\exp\left(\frac{i|X|^2}{4(t-T)}
                         -\frac{i\omega}{t-T}\right)Q(X/|t-T|)
\end{equation}
is an exact solution on either side of \(T\).
Its variance is \((t-T)^2\mathcal{V}(Q)\) and its kinetic energy is \(K(Q)/(t-T)^2+\mathcal{V}(Q)/4\), taking the constant phase of \(Q\) to be zero.
The spatial fourth power integrates to \(\|Q\|_4^4/(t-T)^2\).
Its mass therefore concentrates at the origin, precluding a strong \(L^2\) trace at \(T\).
The untransformed wave cannot scatter, since its mass in a fixed large ball stays positive, whereas free solutions lose all mass on every fixed ball by the factorization in Section~\ref{sec:7.1}.

\section{Global existence and finite-variance scattering}\label{sec:7}

By \eqref{eq:24}--\eqref{eq:25} and Section~\ref{sec:6},
\[
  E(q(t))\ge \tfrac12(1-M/M_c)K(q(t)).
\]
The blowup alternative of Section~\ref{sec:4} gives global existence and a uniform \(H^1\) bound whenever \(M<M_c\).

\subsection{Compactifying time}\label{sec:7.1}

Let \(U(t)=e^{it\Delta}\), and take the unitary Fourier transform with kernel \((2\pi)^{-1} e^{-i X\cdot \xi}\).
Completing the square in the free kernel gives
\[
  U(t)g(X)=\frac{e^{i|X|^2/(4t)}}{2it}
               \mathcal{F}(e^{i|\cdot|^2/(4t)}g)(X/(2t)).
\]
One may first insert a positive heat regularization and then pass by unitarity.
The Fourier transform on the right tends to \(\hat g\) in \(L^2\) as \(|t|\to\infty\).
In particular under \eqref{eq:28} the free solution has the one-sided trace
\begin{equation}\label{eq:35}
  \frac{i\,\operatorname{sgn}t}{2}\widehat g(-X/2)
                              \quad(t\to0^\pm).
\end{equation}
Each trace map is unitary and onto.
Hence a solution on a half-line scatters at its infinite end exactly when its transform has a strong \(L^2\) trace at the corresponding zero endpoint.
If the trace exists, Section~\ref{sec:4} extends the transformed solution across zero.
The \(L^4\) spacetime integral is unchanged under \eqref{eq:28} by the Jacobian.
Local \(L^4\) at the trace then gives finite \(L^4\) on the infinite tail.

For subcritical \(\Sigma\) data choose either nonzero time of the transform.
The transformed datum is again in \(\Sigma\), so the transformed flow exists through zero.
This proves two-sided scattering and finite spacetime norm.
It gives \(H^1\) scattering as well.
Indeed for \(w=\mathcal{C}q,\ s=-1/t\),
\[
  \mathcal{C}(\nabla q)=t\nabla w-iXw/2 .
\]
At zero the limit equals \(-iX/2\) times \eqref{eq:35}, the trace for \(\nabla g\).
The trace belongs to the weighted space, so \(g\in H^1\).
The same \(L^2\) trace argument works for arbitrary sufficiently small \(L^2\) data by Section~\ref{sec:3}.

\subsection{A weight without an initial derivative}\label{sec:7.2}

The conclusion of two-sided \(L^2\) scattering and finite \(L^4\) holds for all subcritical data with \(|X|q_0\in L^2\), even without \(H^1\).
In fact \eqref{eq:22}, smooth dependence and differentiation of \(e^{iX\cdot\xi}q_0\) give
\[
  (iX-2t\nabla)q(t)\in L^2
\]
throughout the local lifetime, in the sense of the combined distribution.
No separate derivative is required.
For \(s=-1/t\) the transform has
\[
  \nabla_X\mathcal{C}q(t,X)
         = |t|^{-1}e^{i\theta}\left(\frac{iY}{2}q(s,Y)-s\nabla_Y q(s,Y)\right).
\]
Thus from a sufficiently small positive or negative original time we have an \(H^1\) transformed datum.
Global \(H^1\) existence supplies the solution up to and through transformed zero.
Inverting on the respective branches and using uniqueness yields both original half-lines and the claim.
The derivative at a nonzero transformed time comes from the initial weight.
A uniform \(H^1\) bound alone does not furnish that weight.

\section{Dynamics at the threshold}\label{sec:8}

\subsection{Compactness and the second singular value}\label{sec:8.1}

On a line put \(\ell=\int p=M/2\), \(\ell_c=\pi\sqrt{3}\), and
\[
  e(f)=\|f'\|_2^2-\tfrac1{12}\int |f|^6 .
\]
By \eqref{eq:30} applied to \(|f|\),
\begin{equation}\label{eq:36}
  e(f)\ge (1-\ell^2/\ell_c^2)\|f'\|_2^2.
\end{equation}
At \(\ell_c\) equality for a nonzero function requires
\begin{equation}\label{eq:37}
  f(x)=\phi_\alpha(x-x_0)\mathbf{e},\quad
   \phi_\alpha(x)=(\sqrt{3}\alpha\,\sech(\alpha x))^{1/2},
   \quad |\mathbf{e}|=1.
\end{equation}
Indeed \(|f|\) is positive and the difference \(\|f'\|_2^2-\|(|f|)'\|_2^2\) is the integral of \(|f|^2|(f/|f|)'|^2\).

\begin{lemma}[Compactness up to a component direction]
Suppose \(\|f_j\|_2^2=\ell_c,\ \|f'_j\|_2=1,\ e(f_j)\to0\).
Then after translations, the distance in \(H^1\) to \eqref{eq:37} tends to zero, allowing the unit vector to vary.
\end{lemma}
\begin{proof}
Set \(a_j=|f_j|\).
The derivative norms of \(a_j\) tend to one by \eqref{eq:36} and \(\int a_j^6\to12\).
The suprema are bounded below by \((\int a_j^6/\ell_c)^{1/4}\).
Translate a point with such a fixed lower bound to zero.
Along a subsequence there is a nonzero weak \(H^1\) limit \(a\), with uniform convergence on compact sets by the \(1/2\)-H\"older estimate.

Mass and derivative squares split by weak convergence.
Sixth powers split between \(a\) and \(a_j-a\) as well, since the mixed terms tend to zero on compact sets and are bounded on the complement by H\"older using the small \(L^6\) tail of \(a\).
If the limit mass \(b\) were strictly below \(\ell_c\), \eqref{eq:36} applied to the two pieces would bound the limiting sixth power by
\[
  12\max(b^2,(\ell_c-b)^2)/\ell_c^2<12.
\]
Thus \(a\) has full mass and must have derivative norm one. This gives strong convergence and the scalar equality case.

On each compact interval \(a_j\) is eventually bounded away from zero.
The integral of \(a_j^2|(f_j/a_j)'|^2\) there tends to zero.
With \(\mathbf{e}_j=f_j(0)/a_j(0)\), the fundamental theorem of calculus gives local uniform convergence of \(f_j/a_j-\mathbf{e}_j\) to zero.
The scalar tails and the vanishing derivative defect give the claimed \(H^1\) approximation.
Applying this argument to any putative countersequence proves the claim.
\end{proof}

\paragraph{Exclusion of higher rank.} Returning to the active coefficient row \(a=G^{-1}f\), we see from \eqref{eq:13} that a nonzero \(f\) in one component line gives a rank-one \(a\).
At \(M=M_c\), if \(\|f'\|_2\) were unbounded along a sequence, dilate each member to derivative norm one.
The scaled energy tends to zero by \eqref{eq:26}.
The lemma and \(L^2\) continuity of \(G^{-1}\) on balls imply distance of the corresponding kernels to rank one tends to zero.
Translations and dilations on the active line, and isometries on the other line, preserve singular values.
A kernel with second singular value \(\sigma_2>0\) is at least \(\sigma_2\) away in Hilbert--Schmidt norm from every rank-one kernel, by testing on a null vector of the latter in the first two right singular directions.
This contradicts \eqref{eq:18}.

In consequence, at the endpoint every datum with \(\rank\mathcal{B} q_0\ge2\) in \(H^1\) has a global uniformly bounded \(H^1\) evolution.
Indeed both directional derivatives of the moving frames are bounded, and translation covariance of the inverse maps in \eqref{eq:13}, \eqref{eq:2} bounds the original derivatives.

Moreover all such \(\Sigma\) data scatter both ways with finite \(L^4\).
The equation \eqref{eq:C} is invariant under simultaneous reflection \((u,v)\mapsto(-u,-v)\).
In each term of \(S\), reflection reverses both the centered primitive and the transverse derivative.
We may therefore use \eqref{eq:28} with \(X/|t|\) on both branches.
The phases and positive dilations are separate unitaries commuting through \(\mathcal{D}\), preserving the rank.
Section~\ref{sec:7.1} therefore applies.
The same argument using Section~\ref{sec:7.2} gives \(L^2\) scattering for finite-variance rank-at-least-two data at \(M_c\).

\subsection{Exact rank-one parametrization}\label{sec:8.2}

For \(\ell>0\) let \(f(t,u),g(t,v)\) be scalar solutions of
\begin{equation}\label{eq:38}
  i f_t+ f''+\tfrac14 |f|^4 f=0,\qquad
                \|f\|_2^2=\|g\|_2^2=\ell
\end{equation}
with the same equation for \(g\). Set \(A=\int_{-\infty}^u |f|^2,\ B=\int_{-\infty}^v |g|^2,\ \Lambda=e^\ell\). Then
\begin{equation}\label{eq:39}
  q=\frac{\sqrt{2}\,f g\,e^{(A+B)/2}}
          {\sqrt{\Lambda-1}\,[1+(e^A-1)(e^B-1)/(\Lambda-1)]}.
\end{equation}
Indeed the inverse scalar frames are \(e^{A/2}f,e^{B/2}g\) of squared norm \(\Lambda-1\), and \eqref{eq:18} divides their product by \(\sqrt{\Lambda-1}\).
Apply \eqref{eq:1} in rank one.
Conversely every nonzero rank-one kernel gives \eqref{eq:39} by the same construction.
The two marginals are \(2|f|^2,2|g|^2\), and \(E_u=e(f), E_v=e(g)\).
The apparent freedom in splitting a constant phase between the factors has no effect.
The data have \(H^1\) regularity exactly when both factors do, by the translations in the two directions.
Finite variance is equivalent to finite variance in both factors.

To compare with the opposite integration ends in Nizhnik~\cite[(5.1)--(5.2)]{NizhR}, set
\[
 a=f e^{-A/2},\qquad b=g e^{B/2}/\sqrt{\Lambda-1},\qquad
 L=\int_{-\infty}^u |a|^2=1-e^{-A},\qquad
 U=\int_v^\infty |b|^2=\frac{\Lambda-e^B}{\Lambda-1}.
\]
Then \(1-LU=e^{-A}[1+(e^A-1)(e^B-1)/(\Lambda-1)]\), so
\(q/\sqrt{2}=ab/(1-LU)\).
Thus the reconstruction is the same up to reparametrization.
The centered trace condition here fixes the evolution of the factors through \eqref{eq:38}.

\paragraph{The decaying Wronskian solution.}

For the comparison with the B\"acklund construction~\cite{BLP} we use the Wronskian formulas (3.14)--(3.21) in the arXiv text of~\cite{Pemp}.
At \(\ell=\ell_c\) take \(f=\phi_\alpha,\ g=\phi_\beta\) from \eqref{eq:37}, suppressing the time phases and allowing translations.
With \(A,B,\Lambda\) as in \eqref{eq:39}, form the real functions
\[
  E_\pm=f^{-1}e^{\pm A/2},\qquad D_\pm=g^{-1}e^{\pm B/2}.
\]
With \(W(a,b)=ab'-a'b\), the identity \(A'=f^2\) gives \(W(E_-,E_+)=1\), and likewise for \(D\). For \(c=\sqrt{\Lambda-1}\) set
\[
  E_{\mathrm{old}}=E_+-E_-,\quad D_{\mathrm{old}}=D_+-D_-,\quad
   \rho_{\mathrm{old}}=2cE_-,\qquad \eta_{\mathrm{old}}=2cD_- .
\]
Then both Wronskians \(W(\rho_{\mathrm{old}},E_{\mathrm{old}})\), \(W(\eta_{\mathrm{old}},D_{\mathrm{old}})\) are \(2c\), and the denominator is
\[
  E_{\mathrm{old}}D_{\mathrm{old}}+\rho_{\mathrm{old}}\eta_{\mathrm{old}}/4
       =\frac{e^{A+B}-e^A-e^B+\Lambda}{fg\,e^{(A+B)/2}}.
\]
The quotient with numerator \(2c\) is exactly \(\sqrt{2} Q\), in the older normalization \(r_{\mathrm{old}}=-\overline{q_{\mathrm{old}}}\), for which the potential in the upper entry has coefficient \(1/2\) on \(S|q_{\mathrm{old}}|^2\).
A reversed convention for \(W\) changes only the constant phase.
The stationary one-dimensional equations also match.
In fact
\[
  E_\pm''/E_\pm+2(\log f)''=f''/f+f^4/4=\alpha^2/4
\]
and likewise for \(D_\pm\).
The backgrounds \(A^{(1)}_{00}=2(\log g)''\), \(A^{(2)}_{00}=-2(\log f)''\) cancel the contributions of \(-\log f-\log g\) to \(A^{(1)}-A^{(2)}\) from the logarithm of the denominator.
What remains is twice the Laplacian of the log of the bracket in \eqref{eq:39}, less \(A''+B''\).
These are exactly the centered fields since \(m=2A'\), \(n=2B'\).
Thus the Wronskian representation gives the same wave, while the sharp inequality in Section~\ref{sec:6} identifies its variational role.

\paragraph{Finite-time classification on a line.}

This is the one-dimensional instance of Merle's minimal-mass theorem~\cite{Merle}.
We give a proof for \(H^1\) at \(\ell=\ell_c\) in our normalization.
The scalar flow obeys the continuation criterion of Section~\ref{sec:2.3} by translation differentiability.
Energy is conserved by taking a variation as in \eqref{eq:24}, or by \eqref{eq:26}.
Let the right endpoint \(T\) be finite.
Then \(\|f'\|_2\to\infty\), and the lemma after dilation gives concentration of all mass in intervals of radii tending to zero up to translation, along every sequence of times approaching \(T\), after subselection.

To control the centers, apply \(e(e^{i\lambda\chi}f)\ge0\) with real bounded Lipschitz \(\chi\) and minimize the quadratic in \(\lambda\).
For \(j=\operatorname{Im}(\bar f f')\),
\begin{equation}\label{eq:40}
  \left|\int\chi' j\right|\le
            \sqrt{e(f)}\left(\int|\chi'|^2 |f|^2\right)^{1/2},\qquad
   \frac{d}{dt}\int\chi |f|^2=2\int\chi' j .
\end{equation}
Both relations hold by approximation.
Thus every compact smooth test integral has a limit at \(T\).
For a cutoff equal to one on \([-R,R]\) and zero outside \([-2R,2R]\) the variation over a fixed finite time is \(O(1/R)\).
This gives tightness and excludes escape of the centers.
The unique measure limit must therefore be \(\ell_c\delta_{x_*}\).

For \(\chi_R=\min((x-x_*)^2,R^2)\) the moment thus tends to zero at \(T\) for each \(R\).
Since \(|\chi_R'|^2\le4\chi_R\), \eqref{eq:40} bounds the derivative of the square root of that moment by \(2\sqrt{e(f)}\), using a positive regularization if necessary.
Monotone convergence gives
\[
  V_*(t)=\int(x-x_*)^2|f(t,x)|^2
                    \le4 e(f)(T-t)^2 .
\]
The scalar virial identity is \(V_*''=8e(f)\), by \eqref{eq:27} after division by two, or by direct integration of the current.
Thus for constants \(c_0,c_1\),
\[
  V_*(t)=c_0+c_1(T-t)+4e(f)(T-t)^2 .
\]
The bound \(0\le V_*(t)\le4e(f)(T-t)^2\) gives \(c_0=0\) on letting \(t\uparrow T\).
Dividing by \(T-t\) and taking the same limit gives \(c_1=0\).
Hence \(c_0=c_1=0\) and \(V_*(t)=4e(f)(T-t)^2\).
Consequently
\[
  e(e^{i(x-x_*)^2/(4(T-t))}f(t))
         =e(f)+\frac{V_*'(t)}{4(T-t)}+\frac{V_*(t)}{4(T-t)^2}=0 .
\]
By \eqref{eq:37} and uniqueness these are precisely the scalar conformal solitons.
More explicitly on either side of their singular time they have the form
\begin{equation}\label{eq:41}
  \frac{e^{i\gamma}}{|t-T|^{1/2}}
   \exp\left(\frac{i(x-x_*)^2}{4(t-T)}-\frac{i\alpha^2}{4(t-T)}\right)
   \phi_\alpha\left(\frac{x-x_*}{|t-T|}-c\right),\qquad c\in\mathbb{R}.
\end{equation}
At a fixed time the parameters realize any rephased equality datum above.
The scalar conformal calculation uses a half power and \(\theta_{xx}=1/(2t)\).
Also \(\phi_\alpha''/\phi_\alpha+\phi_\alpha^4/4=\alpha^2/4\).
These facts verify \eqref{eq:41} directly.
Reversal with conjugation handles left endpoints.

Returning to \eqref{eq:39}, we obtain a finite \(H^1\) endpoint at \(M_c\) precisely at the first singularity of a factor of type \eqref{eq:41} in the chosen direction.
The other can be \emph{any} critical-mass \(H^1\) factor regular through that endpoint, or another \eqref{eq:41} singular at the same endpoint.
To check maximality, \eqref{eq:13} and translations bound each active \(\|f'\|_2\) by \(C_M\|\partial_u q\|_2\) and conversely, and likewise for \(g\).
Thus singularity of either factor is sufficient.

\paragraph{Infinite rays.} For \(\Sigma\) data there is also a complete classification on an infinite regular ray.
If the solution fails to scatter along this ray, its transform has a finite singular endpoint at zero by Section~\ref{sec:7.1}.
In \eqref{eq:39} apply the scalar conformal transformation to each factor, using positive spatial dilations.
By \eqref{eq:41} at least one transformed factor has singular time zero.
Undoing the transformation, that original factor is exactly a traveling soliton
\begin{equation}\label{eq:42}
  e^{i\gamma+i\xi x-it\xi^2+i\alpha^2t/4}\,
                   \phi_\alpha(x-x_0-2\xi t).
\end{equation}
Conversely \eqref{eq:42} prevents scattering because mass in a strip of fixed width translating along that axis stays positive.
For a free evolution the mass in every such strip goes to zero uniformly over strip locations by the scaled Fourier formula and absolute continuity of the one-dimensional marginal.

In fact a bound direction forces the global \(L^4\) integral on the ray to diverge.
For the other factor its variance grows at most quadratically by \eqref{eq:27}, so a strip of width \(C(1+|t|)\) contains over three quarters of the mass.
Intersect with a fixed-width strip containing over three quarters in the bound direction and apply Cauchy--Schwarz to get a spatial fourth power integral at least \(c/(1+|t|)\).
At a finite endpoint one strip of width \(O(|T-t|)\) and one of bounded width give the same logarithmic divergence for \(\Sigma\) data.

This description allows one bound and one dispersive direction.
For instance choose \eqref{eq:42} on one line and on the other a scattering critical datum from Section~\ref{sec:9}.
The second marginal disperses, so no common dilation, translation, boost or simultaneous conformal transform of a two-bound-direction wave accounts for this entire family.

\subsection{Finite variance at threshold without an initial derivative}\label{sec:8.3}

The alternatives also classify all finite-variance initial data in the strong approximation class.
The higher-rank case was handled in Section~\ref{sec:8.1}.
In rank one apply the scalar argument of Section~\ref{sec:7.2} to the two factors separately, starting on a short regular interval to either side of the initial time zero.
Each transformed factor has \(H^1\) regularity at a finite transformed time.
A finite original singularity away from the initial time would correspond to a finite nonzero transformed endpoint.
The transformed factor cannot have a strong trace there since transforming back would extend the original solution.
It is therefore \eqref{eq:41}.

An infinite regular ray without scattering likewise forces a finite transformed singularity at zero for at least one of the two factors.
If both had traces, \eqref{eq:39} and \eqref{eq:35} would give scattering.
The singular factor at transformed zero gives \eqref{eq:42} on the original ray.

For clarity, inverting \eqref{eq:41} with transformed singular time \(S\ne0\) gives a scalar conformal soliton with singular time \(-1/S\).
Indeed the absolute scale after inversion is \(1/|1+St|\), the argument of the real profile is affine in \(x,t\) divided by \(|1+St|\) on each branch, and the quadratic phase is obtained by completing the square.
Equivalently the inverted factor is in \(\Sigma\) at any interior time and has a finite singular endpoint, so the already proved \(H^1\) classification applies.

If just one factor is singular there, the other can be any finite-variance factor regular through that first endpoint.
To check its weighted regularity is sufficient for the strip arguments, observe that the bounded-width conclusion near a finite regular endpoint follows just from tightness of a strongly continuous \(L^2\) curve.
On an infinite ray the other factor either scatters, hence its mass is tight on the scale \(1+|t|\) by the one-dimensional free formula, or it is itself \eqref{eq:42}.
This proves the same fourth-power divergence without an \(H^1\) assumption.

\section{Above threshold and the role of the phase}\label{sec:9}

\paragraph{Negative energy.} If \(E(q_0)<0\) and \(q_0\in\Sigma\), the polynomial
\[
  \mathcal{V}(0)+t\mathcal{V}'(0)+8t^2 E(q_0)
\]
has a negative and a positive zero.
Positivity of the variance for nonzero \(L^2\) functions confines the lifetime between the two zeros.
Section~\ref{sec:4} gives blowup of the gradient at both finite endpoints.
In fact negative energy in just one direction and finite second moment there suffice by \eqref{eq:27} and the same argument, with the directional weight obtained from \eqref{eq:22}.
For each \(M>M_c\), take \(q_0=cQ\) with \(c^2=M/M_c\).
Its energy is \(K(Q)c^2(1-c^2)/2<0\).

\paragraph{Scattering with a single maximum.} We construct examples with a unique strict maximum and no other critical point of the intensity, scattering both ways at \emph{any} prescribed positive mass.

Fix \(\ell=M/2\).
On \(0<s<1\) put \(w(s)=s(1-s)e^{-C(s-1/2)^2}\), and solve \(ds/dx=w(s)\), \(s(0)=1/2\).
Simple endpoint zeros give an increasing bijection \(\mathbb{R}\to(0,1)\) with exponential tails.
Let \(b(x)=\sqrt{\ell w(s(x))}\).
Then \(b\) is Schwartz, since every derivative is \(b\) times a smooth bounded function of \(s\), and \(\int b^2=\ell\).
For both scalar initial data take \(e^{iR x^3}b(x)\).
The log modulus in \eqref{eq:39}, up to a constant and with \(s=s(u),z=s(v)\), equals
\[
  \tfrac12\log w(s)+\tfrac12\log w(z)
   -\log\left(e^{\ell/2}\cosh(\ell(s+z-1)/2)-\cosh(\ell(s-z)/2)\right).
\]
The parenthesis is strictly positive on the closed square, since twice it equals \([\Lambda-1+(e^{\ell s}-1)(e^{\ell z}-1)]e^{-\ell(s+z)/2}\).
Its log has bounded Hessian there.
Choose \(C\) larger than the supremum of the Hessian operator norm.
The displayed function is then strictly concave in the two mass coordinates and symmetric under simultaneous reflection about the midpoint.
The midpoint is its only critical point, a strict maximum, and the monotone coordinate changes preserve that assertion.
All initial profiles in the original coordinates are Schwartz.

\paragraph{Smallness of the free evolution.} For any real \(A,B\), \(R\ge1\),
\[
  \left|\int b(x)e^{i(Rx^3+Ax^2+Bx)}\,dx\right|
                   \lesssim_b R^{-1/3}.
\]
The region where the absolute second derivative is at most \(R^{2/3}\) has length \(O(R^{-1/3})\).
On each remaining interval the first derivative is monotone with slope of magnitude at least \(R^{2/3}\).
Discard where its absolute value is at most \(R^{1/3}\), of the same small length, and integrate by parts on the remainder using bounded variation of the reciprocal derivative and \(\|b'\|_1<\infty\).
Consequently the free solution has supremum at most \(C_b R^{-1/3}|t|^{-1/2}\).

For a smooth compactly supported amplitude on \([-L,L]\), if \(|t|\le (24LR)^{-1}\) the second derivative \(6Rx+1/(2t)\) in the kernel has absolute value at least \(1/(4|t|)\) and constant sign on that support.
The same first-derivative splitting at \(|t|^{-1/2}\) gives a bound \(O_b(|t|^{1/2})\) for the oscillatory integral, hence \(O_b(1)\) for the solution.
On the complementary times integrate the cubic estimate to obtain \(O_{b,L}(R^{-1/3})\) for the fourth power integral.
Approximation of \(b\) in \(L^2\) and \eqref{eq:15} treat the tails uniformly in \(R\).
Thus
\[
  \|U_1(t)(e^{iRx^3}b)\|_{L^4_t L^\infty_x}\longrightarrow0.
\]
For \eqref{eq:38} the source norm is bounded by \(\|f\|_{L^4 L^\infty}^4\|f\|_{L^\infty L^2}/4\), and for a difference the pointwise bound is \(C(|f|^4+|\tilde f|^4)|f-\tilde f|\).
A contraction on a small \(Y\)-ball around the free solution on each ray follows for large \(R\), even at the prescribed large mass.
Thus both scalar solutions scatter by integrability of their sources.

The scalar analogue of \eqref{eq:35} supplies strong traces after conformal transformation.
Formula \eqref{eq:39} is continuous in \(L^2\) at fixed \(\ell>0\) since the primitives converge uniformly and the products converge in \(L^2\) on the plane.
Its positive-dilation transform therefore has a trace, proving scattering and finite \(L^4\) by Section~\ref{sec:7.1}.
This example uses complex phases and makes no assertion about the entire class of nonnegative single humps.

\section{A Morawetz identity in mass coordinates}\label{sec:10}

The following estimate separates decay of the peak density from the spacetime control required for scattering.
In either direction let \(f\) be the moving frame solving \eqref{eq:14}, \(p=|f|^2\), \(F=f^* f\), \(j=\operatorname{Im}(f'f^*)\), \(\ell=\int p\), and put
\[
  s(t,x)=\int_{-\infty}^x p(t,y)\,dy,\qquad
   D_0=p|f'|^2-|f'f^*|^2\ge0 .
\]
Unlike the normalized coordinate in Section~\ref{sec:6}, this \(s\) runs from \(0\) to \(\ell\).
For \(H^1\) data with \(0<M<M_c\), and also at \(M_c\) when the kernel rank is at least two, we have
\begin{equation}\label{eq:43}
  \begin{gathered}
   \int_{\mathbb{R}^2_{t,x}}\!\!\big(p^4+|p'|^2+\|F'\|_{\mathrm{HS}}^2\big)\,dt\,dx
               +\int_{\mathbb{R}}\|p(t)\|_\infty^3\,dt <\infty,\\
   \|p(t)\|_\infty\longrightarrow0\qquad (|t|\to\infty).
   \end{gathered}
\end{equation}
The two actual marginals of \eqref{eq:C} are twice these \(p\)'s. The estimate also holds on a component space of infinite dimension.

\paragraph{The action.} For smooth data the Hermitian matrix \(W=\frac12\int_{-\infty}^x p'F\) in \eqref{eq:14} gives \(fW'f^*=p'p^2/2\).
Thus
\[
  p_t=-2j',\qquad s_t=-2j,\qquad
   j_t=(p''/2-2|f'|^2+p^3/6)' .
\]
These local laws retain the scalar pressure even when the full scalar equation fails. For \(a>0\), define
\[
  \begin{gathered}
   k=\frac{\pi}{\ell+2a},\qquad w(s)=\csc(k(s+a)),\\
   h(s)=k^{-1}\log\tan(k(s+a)/2),\qquad b(s)=k\cot(k(s+a)).
   \end{gathered}
\]
Write dots for derivatives in \(s\). Then \(\dot h=w,\ \dot w=-wb,\ \ddot w=w(k^2+2b^2)\).
For \(\mathcal{A}_a=\int h(s) j\,dx\) the laws and integration by parts yield
\begin{equation}\label{eq:44}
  \begin{aligned}
   \mathcal{A}_a'
   &=\int w\big(-2j^2-p p''/2+2p|f'|^2-p^4/6\big)\,dx\\
   &=\int\left[w\big((p')^2+2D_0\big)-(w+\ddot w)p^4/6\right]dx\\
   &=\int w\left[(p'-b p^2)^2+2D_0+(3k^2-1)p^4/6\right]dx .
  \end{aligned}
\end{equation}
Indeed \(|f'f^*|^2=(p')^2/4+j^2\).
The cross term in the last square integrates to \(\frac23\int \frac{d}{ds}(wb)p^4=-\frac23\int\ddot w p^4\).
The action obeys
\[
  |\mathcal{A}_a|\le \|f'\|_2\left(\int_0^\ell |h(s)|^2\,ds\right)^{1/2}.
\]
This bound stays finite as \(a\downarrow0\) by square integrability of the endpoint logarithms.
The integrated law for fixed \(a\) passes by \(H^1\) approximation, since the mass coordinates converge uniformly and all terms on the last line are continuous there.
Below threshold choose \(a>0\) so \(3k^2>1\).
All weights are bounded for fixed \(a\), and \(w\ge1\).
Integration proves the first bound of \eqref{eq:43} since
\(\|F'\|_{\mathrm{HS}}^2=(p')^2+2D_0\).

\paragraph{The limiting weight.} At \(\ell=\ell_c\) first integrate \eqref{eq:44} on a finite time interval.
The negative coefficient of \(p^4\) tends to zero.
To justify this even at the endpoints, \(p(x)\le2\|f'\|_2\sqrt{\min(s,\ell-s)}\), by integrating \(p'\) from either end.
Thus \(\int w p^4\,dx=\int w p^3\,ds\) is bounded on such intervals uniformly for small \(a\), since \(w\lesssim 1/\min(s,\ell-s)\).
Use Fatou for the other terms, with zero contributions where \(p=0\), then increase the time interval to the full line.
With \(k_0=1/\sqrt{3}\), \(w_0=\csc(k_0s), b_0=k_0\cot(k_0s)\), this proves integrability in time of
\begin{equation}\label{eq:45}
  D_*=\int w_0[(p'-b_0p^2)^2+2D_0]\,dx.
\end{equation}

\paragraph{Coercivity at higher rank.} To exploit the second singular value in \eqref{eq:45}, we compare the density with the extremal sine profile.
In the mass coordinate \(s\in(0,\ell)\) set \(d(s)=p(x(s))^{3/2}\) on the positive components, extending by zero elsewhere.
The image of the zero set has measure zero by absolute continuity of \(s(x)\).
The extension is continuous on the open interval since \(p\) vanishes at every intervening endpoint.
On every compact subinterval it belongs to \(H^1\), by summation and zero extension across component endpoints, since \(\int|\dot d|^2 ds=\frac94\int |p'|^2 dx\).
Then
\[
  \int d^2\,ds=\int p^4\,dx,\qquad
   \int w_0|\dot d-\tfrac32 b_0 d|^2 ds\le\tfrac94 D_*.
\]
With \(r(s)=\sin(k_0s)^{3/2}\), integrate \(\frac{d}{ds}(d/r)\) from the midpoint and use Cauchy--Schwarz.
Since \(1/(w_0 r^2)=\csc^2(k_0s)\), one obtains
\begin{equation}\label{eq:46}
  |d(s)-d(\ell/2)r(s)|\le C\sqrt{D_*}\min(s,\ell-s).
\end{equation}
In particular \(|d(\ell/2)|\lesssim \|d\|_2+\sqrt{D_*}\) and \(\int b_0^2 d^2\lesssim \|d\|_2^2+D_*\).

We claim \(\|d\|_2^2\lesssim_{\sigma_2} D_*\) when the second singular value is bounded below by a positive constant.
Otherwise dilate a sequence to \(\int p^4=1\), which scales \(D_*\) by the same factor and preserves the singular values.
Then \eqref{eq:46} gives convergence on the full interval to a positive multiple of \(r\), with a uniform lower bound on each closed interior subinterval.
There the unit direction \(e=f/|f|\) satisfies
\[
  D_0\,dx=d^2\big(|\dot e|^2-|\dot e e^*|^2\big)\,ds .
\]
The derivative of the orthogonal projection \(e^*e\) has squared Hilbert--Schmidt norm \(2(|\dot e|^2-|\dot e e^*|^2)\).
Thus each projection is uniformly close on the subinterval to that at its midpoint, by \eqref{eq:45} and the fundamental theorem of calculus.
Projecting each \(f\) onto its component line at \(s=\ell/2\) therefore loses vanishing squared mass on every such subinterval, and at most twice the excluded endpoint length on the remainder.
This approximates the rows by rank-one rows in \(L^2\), contradicting Section~\ref{sec:8.1} after \(G^{-1}\).
The claim and the bound on \(b_0 d\) now give \(\int (p')^2+\int p^4\lesssim_{\sigma_2}D_*\), proving the first part of \eqref{eq:43} at the endpoint.

Finally \(\|p\|_\infty^3\le(9/4)\ell\int(p')^2\) by integrating \((p^{3/2})'\).
For uniform continuity in time, \(p_t=-2j'\) is bounded in \(H^{-1}\) and \(p\) is uniformly bounded in \(H^1\).
Interpolation gives uniform continuity in \(L^2\), hence also in \(L^\infty\) by the one-dimensional Sobolev bound for differences.
Integrability of the cube proves the stated limit.

In particular, a nonzero subcritical \(H^1\) orbit cannot be precompact up to translations and modulations at fixed scale.
Such compactness would keep a fixed positive fraction of the mass in a strip of bounded width, contradicting \eqref{eq:43}.
A time-dependent dilation changes that width.
We next identify the scale-invariant spacetime quantity needed for scattering.

\section{The marginal criterion for scattering}\label{sec:11}

We prove Theorem~\ref{thm:criterion}. At any mass, two-sided \(L^2\) scattering is equivalent to the bound
\begin{equation}\label{eq:47}
  \int_I\left(\||D_u|^{1/2}m\|_2^2+
                      \||D_v|^{1/2}n\|_2^2\right)\,dt<\infty .
\end{equation}
Here \(I\) is the maximal lifespan. The tensor \(F\) requires no separate spacetime hypothesis.
In particular, for each finite \(L\) there is \(\delta(L)>0\) such that all data with
\begin{equation}\label{eq:48}
  M(q_0)\le L,\qquad
           \|\mathcal{B} q_0\|_{\mathrm{op}}\le\delta(L)
\end{equation}
scatter and have finite global \(L^4\), with no weight hypothesis.
The operator norm in \eqref{eq:48} is of the kernel between the two lines.
This includes arbitrarily large masses.
For fixed mass \(M\), use \(d\) equal singular values \((e^{M/(2d)}-1)^{1/2}\) and let \(d\) increase.

\subsection{Proof of the criterion}\label{sec:11.1}

On any time interval \(J\) write \(\eta_J=\||D|^{1/2}p\|_{L^2_{t,x}(J)}\) on one line and \(Y_J=\|f\|_{Y(J)}\).
Frequency splitting gives the pointwise-in-time inequality
\[
  \|p\|_4\lesssim \|p\|_1^{1/4}\||D|^{1/2}p\|_2^{3/4}.
\]
Indeed each band of scale \(N=2^j\) is bounded in \(L^4\) by both \(C N^{3/4}\|p\|_1\) and \(C N^{-1/4}\||D|^{1/2}p\|_2\) using the rescaled kernel, Young's inequality and Plancherel.
Sum the first below \(N=\||D|^{1/2}p\|_2/\|p\|_1\), the second above, with the zero case immediate.
Since \(\|F\|_{\mathrm{HS}}=p\) pointwise, \eqref{eq:15}--\eqref{eq:17} now give
\begin{equation}\label{eq:49}
  Y_J\le\sqrt\ell+C\sqrt\ell\,( \eta_J^{3/2}Y_J+\eta_J Y_J^2).
\end{equation}
In detail the separated contribution is bounded by
\(C\|f\|_{L^4 L^\infty}\|p\|_{L^{8/3}L^4}^2\) and the comparable contribution by \(C\sqrt\ell\, \eta_J \||D|^{1/2}F\|_2\).
This proves \eqref{eq:49}.

The full lifespan is the intersection of the two directional lifespans.
In one direction this follows from \eqref{eq:18}.
For the converse, on any compact part of the full lifetime, \eqref{eq:11}, \eqref{eq:13}, \eqref{eq:19} and Section~\ref{sec:2} give a finite cover by local existence neighborhoods with a uniform positive time for either directional flow.
Up to any alleged earlier directional endpoint the current active row is just an isometric embedding of the independently evolved coefficient row into the inactive line.
The closed subspace spanned by the embedded basis is preserved, by \eqref{eq:11}--\eqref{eq:14} and uniqueness.
Solving and pulling back gives the same additional existence time for the coefficient row, a contradiction.

If \eqref{eq:47} holds, partition each ray into finitely many intervals where \(\eta_J\) is small depending only on \(\ell\).
On each, \eqref{eq:49} and continuity with respect to the upper endpoint bound \(Y_J\) by \(2\sqrt\ell\) for \(\ell>0\).
In particular the sources are integrable.

A finite endpoint then gives a strong free Duhamel trace for the two frames and extends the solution by Section~\ref{sec:2}.
On infinite rays the same integrability gives scattering of both frames.

To see its consequence for the original equation, apply the one-dimensional positive-dilation conformal transform to each frame.
The free kernel in one dimension gives a strong trace of each transformed frame at zero, just as in \eqref{eq:35}, with constant of modulus \(1/\sqrt{2}\) and scaled, possibly reflected, Fourier argument.
The map \(G^{-1}\) commutes with this transformation of spatial data.
Hence the transformed coefficient rows have strong traces.
Each nonzero column divided by its fixed \(\sigma_j\) converges in \(L^2\) and remains orthonormal at the limit.
The uniform tail bound in \eqref{eq:18} gives a strong trace of the transformed kernel.
Applying \eqref{eq:2} and \eqref{eq:35} proves scattering of \(q\).

Conversely, if \(q\) scatters then on the tail the positive-dilation transform extends through zero by \eqref{eq:35} and Section~\ref{sec:4}.
The marginal of the transform is \(|t|^{-1}m(-1/t,u/|t|)\) and likewise for \(n\).
Its squared spatial half-derivative norm scales by \(|t|^{-2}\), exactly the time Jacobian.
Thus \eqref{eq:47} follows from the local estimate \eqref{eq:15} on a finite cover of the compactified time intervals.

\paragraph{Scattering in the energy space.} This argument also shows that for \(H^1\) data satisfying \eqref{eq:47} the scattering is in \(H^1\).
The transformed datum at a nonzero time may lack a full derivative.
The original gradient still gives a combined derivative there.
The Galilean identity centered at time zero propagates this combined derivative through zero.
More explicitly, for \(w=\mathcal{C}q\) with the signed argument in \eqref{eq:28}, at fixed \(t_0\ne0\) the map
\[
  \xi\longmapsto e^{iX\cdot\xi-it_0|\xi|^2}w(t_0,X-2t_0\xi)
\]
is differentiable in \(L^2\) at zero because it equals the transform of the spatial translation \(q(-1/t_0,Y-2\xi)\).
Flow differentiability on the compact interval to zero and \eqref{eq:22} give convergence in \(L^2\) of \((iX-2t\nabla)w(t)\) to \(iXw(0)\).
Since \(\mathcal{C}(\nabla q)=-(iX-2t\nabla)w/2\), \eqref{eq:35} gives the assertion.
In particular this upgrade applies to all \(H^1\) examples of scattering above.

\subsection{Small operator norm}\label{sec:11.2}

There is an improvement for the \emph{scalar} contraction in the free bilinear estimate.
Regard a row \(a(x)\) as a Hilbert--Schmidt operator \(\mathsf{a}\) from the component space to \(L^2_x\).
For a second row \(b\),
\begin{equation}\label{eq:50}
  \big\||D|^{1/2}\big((U_1 a)(U_1 b)^*\big)\big\|_{L^2_{t,x}}
   \le C\|\mathsf{a}\mathsf{b}^*\|_{\mathrm{HS}}
   \le C\|\mathsf{a}\|_{\mathrm{op}}\|b\|_2 .
\end{equation}
The Jacobian proof of \eqref{eq:15} before estimating its numerator gives exactly the integral of \(|\hat a(\xi)\hat b(\eta)^*|^2\) times a universal constant.
This is the squared Hilbert--Schmidt norm by unitarity.
The same bound holds with the operator norm on the other input.

Write \(f=U_1 f_0+d\) and \(B_J=\|\mathcal{N}(f)\|_{L^1_J L^2}\) on a ray segment starting at zero.
In each cross term of the density, apply \eqref{eq:50} to the free part and a free piece of \(d\), then integrate the forcing.
This gives
\begin{equation}\label{eq:51}
  \begin{aligned}
   \eta_J&\le C\left[\|\mathsf{f}_0\|_{\mathrm{op}}(\sqrt\ell+2B_J)+B_J^2\right],\\
   B_J&\le C\sqrt\ell\,\big[\eta_J^{3/2}(\sqrt\ell+B_J)
                                +\eta_J(\sqrt\ell+B_J)^2\big].
   \end{aligned}
\end{equation}
For \(\ell\le L/2\) and \(B_J\le1,\ \eta_J\le1\), these imply
\(B_J\le C_L(\|\mathsf{f}_0\|_{\mathrm{op}}+B_J^2)\).
Choose a small \(b\in(0,1)\) with \(C_L b^2<b/4\) and \(C b^2<1/4\) in the first bound on \(\eta_J\).
For sufficiently small \(\|\mathsf{f}_0\|_{\mathrm{op}}\), \eqref{eq:51} gives \(\eta_J<1/2,\ B_J<b/2\) whenever \(B_J\le b\).
Starting at zero, continuity proves the bounds on the whole lifetime.
Finally \(f_0=T_{f_0}a_0\) gives \(\|\mathsf{f}_0\|_{\mathrm{op}}\le(1+\ell/2)\sigma_1\) in both directions.
This proves \eqref{eq:48} by \eqref{eq:47}.

\subsection{Density and stability of scattering data}\label{sec:11.3}

Two-sided scattering is open in \(L^2\) by local stability on a compact original time interval and on two compact transformed intervals extending to zero.
At each mass \(0<M\le M_c\) it is relatively open and dense on the \(L^2\) mass sphere, also on the \(H^1\) sphere in its own topology.
Below threshold use smooth approximations normalized to that mass.

At threshold use finite sums of Schwartz products approximating the inverse kernel, adding a small orthogonal product if necessary so that the rank is at least two.
Normalize the \emph{kernel} by a scalar tending to one to give \eqref{eq:19} the desired value.
This is possible by strict monotonicity and continuity in the scalar, and convergence at each fixed scalar.
Apply \(\mathcal{D}\) and Section~\ref{sec:8.1}.

\subsection{Profiles with separated velocities}\label{sec:11.4}

A profile decomposition aimed at \eqref{eq:47} would have to control the error from adding solutions of \eqref{eq:14}.
Even profiles with widely separated velocities can produce a nonvanishing error in \(L^1_tL^2_x\).

\begin{remark}[A nonvanishing quintic interaction]
Take real unit rows \(e=(1,0)\) and \(b=(c,d)\), with \(c,d>0\) and \(c^2+d^2=1\).
Let \(a\) solve the scalar equation \eqref{eq:38} with strictly positive real Schwartz initial profile \(\phi\), for instance a Gaussian.
For \(N>0\) set
\[
 A=a(t,x),\qquad B=a(t,x-2Nt),\qquad \theta=Nx-N^2t,\qquad
 f_1=Ae,\quad f_2=e^{i\theta}Bb,\quad r=f_1+f_2.
\]
Both \(f_i\) solve \eqref{eq:14}. Write \(z=\bar A B e^{i\theta}\). Then
\[
 \begin{aligned}
 p_r&=|A|^2+|B|^2+c(z+\bar z),\\
 F_r&=|A|^2e^*e+|B|^2b^*b+ze^*b+\bar z b^*e .
 \end{aligned}
\]
The phase derivative contributes \(iNc(z-\bar z)F_r\) to \(p_r'F_r\). Its zero harmonic is
\[
 iNc\,|AB|^2(b^*e-e^*b).
\]
On \(0\le t\le N^{-1}\), all amplitudes are uniformly bounded in \(W^{1,1}\) for large \(N\).
Each remaining order-\(N\) term has a nonzero harmonic, so integration by parts in the lower primitive gives a uniform \(O(1)\) bound in \(L^\infty_x\), including the boundary term.
Terms in which the derivative misses the phase have bounded \(L^1_x\) norm.
Thus
\[
 \mathcal{N}(r)=\frac{iNc}{2}\,r(b^*e-e^*b)
           \int_{-\infty}^x |A(t,y)B(t,y)|^2\,dy+O_{L^2_x}(1).
\]
The skew matrix is \(d\) times an orthogonal matrix.
For \(0\le x\le1\) the integral is bounded below uniformly by restricting to \(-1\le y\le0\), since \(0\le2Nt\le2\) and \(a(t)\to\phi\) uniformly.
On the same interval \(|r|\ge d|B|\) is also bounded below.
The individual sources have bounded \(L^2_x\) norms.
Integrating over this short interval gives
\[
 \liminf_{N\to\infty}
 \|\mathcal{N}(r)-\mathcal{N}(f_1)-\mathcal{N}(f_2)\|_{L^1([0,1/N];L^2_x)}>0 .
\]
One may take \(\phi\) of arbitrarily small positive mass.
The example rules out the vanishing-error assertion for this sum of profiles even in the small-data regime.
Section~\ref{sec:profiles} retains this interaction by using a common potential.
\end{remark}

\section{The unweighted estimate on a line}\label{sec:row}

\subsection{\texorpdfstring{T\kern0.04em wo}{Two} obstacles to a direct estimate}
To see the low-frequency difficulty in passing from \eqref{eq:43} to \eqref{eq:47}, take a nonzero real \(\phi\in C_c^\infty(\mathbb{R})\) of arbitrarily small mass and set
\[
 L(t)=(1+t^2)^{1/5},\qquad
 f(t,x)=L^{-1/2}\phi(x/L)\exp\big(iL'x^2/(4L)\big).
\]
This test path has constant mass and bounded \(H^1\) norm.
Its density \(p=|f|^2\) satisfies the exact continuity equation, since \(2j=(L'/L)xp\).
By scaling, for positive constants \(c_1,c_2\),
\[
 \int|p_x|^2+\int p^4+\|p\|_\infty^3=c_1 L^{-3},\qquad
 \||D|^{1/2}p\|_2^2=c_2 L^{-2}.
\]
The first expression is time integrable and the peak tends to zero.
The second has a divergent integral even though its part above any fixed positive frequency is integrable.
The path cannot solve \eqref{eq:14}, since its positive energy is a sum of multiples of \(L^{-2}\) and \((L')^2\) and tends to zero.
The example isolates precisely what decay and the full-derivative estimate leave uncontrolled.

Nor can one impose finite variance by applying a quadratic phase before the energy estimate.
For instance \(q_0=c(1+|X|^2)^{-3/4}\), \(c\ne0\), is in \(H^1(\mathbb{R}^2)\) but \(Xq_0\notin L^2\).
Multiplication by \(e^{i\lambda |X|^2}\), \(\lambda\ne0\), takes this datum out of \(H^1\).
The free quadratic phases used below act only on \(L^2\).

\subsection{A dimension-independent bound}
In Sections~\ref{sec:row}--\ref{sec:rigid} the row \(f\) is a moving frame, not the coefficient row \(G^{-1}f\).
Its mass \(m=\ell\) is a number, \(p\) is the scalar density and \(F\) the matrix density. The physical marginal is \(2p\).
\[
 \begin{gathered}
 p=ff^*,\quad F=f^*f,\quad m=\int p=M/2,\quad m_c=\pi\sqrt3,\\
 i f_t+f_{xx}+fW=0,\qquad W=\tfrac12\partial_x^{-1}(p_x F).
 \end{gathered}
\]
The primitive starts at \(-\infty\), as derived in Section~\ref{sec:1.6}.
For rough rows it is interpreted by the estimates below.
It is Hermitian, and we take Hilbert--Schmidt norms of matrices unless otherwise specified.
All separable component spaces can be embedded isometrically in \(\ell^2\).
With unitary spatial Fourier transform set
\begin{equation}\label{eq:52}
 B(f;I)=\int_I\!\int |\zeta|\,\|\widehat F(t,\zeta)\|^2\,d\zeta\,dt ,
 \qquad
 \delta_1(f)=\inf_{\substack{|e|=1\\ z\in L^2(\mathbb{R})}}\|f-ze\|_2 .
\end{equation}
In particular \(B\) is additive over disjoint time intervals.
Since \(p=\|F\|\), the difference formula for the homogeneous half derivative gives
\(\||D|^{1/2}p\|_{L^2_{t,x}(I)}^2\le B(f;I)\).
Indeed the quadratic forms are the same constant times the integrals of squared increments divided by the squared increment length, by Plancherel.

\begin{theorem}[Uniform row estimate]\label{thm:row}
On every interval of existence of \eqref{eq:14}, \(B(f;I)\) is bounded in terms of \(m_0\) alone for \(m\le m_0<m_c\).
For \(m=m_c\) it is bounded in terms of \(b>0\) if \(\delta_1(f(t))\ge b\) throughout \(I\).
Both bounds are independent of the component dimension.
\end{theorem}

In each direction of \eqref{eq:18}, \(\sigma_2(\mathcal{B}q_0)>0\) gives the required uniform separation.
In fact \(G^{-1}\) preserves a single component line by \eqref{eq:13}, or by the equation for \(R\) split along that line and its orthogonal complement.
The Lipschitz bound on mass balls from Section~\ref{sec:1.6}, applied to \(f\) and its orthogonal projection onto a line, gives
\[
 \sigma_2(\mathcal{B}q_0)\le C(m)\delta_1(f(t)).
\]
Here the lower bound on the distance of \(G^{-1}f(t)\) to rank one follows exactly as in Section~\ref{sec:8.1}.
The bound holds on the entire individual row lifetime, since the inactive basis in \eqref{eq:18} can be held fixed.

The proof of Theorem~\ref{thm:row} occupies the next sections.
A packet to the left of a second packet can still rotate it by a spatially constant matrix.
We first transport every summand by the same potential.
Only after controlling the higher frequencies will we compare each packet with its autonomous evolution.

\subsection{Splitting the primitive}
In \(Y(I)\) from Section~\ref{sec:2} either endpoint may serve as initial time.
Here \(S(t)=U_1(t)\) denotes the free group in \eqref{eq:15}, not the planar operator \(S\).
For a free row \(S(t)a\) the scalar half-derivative estimate improves to
\[
 \big\||D|^{1/2}|S(t)a|^2\big\|_{L^2_{t,x}}
 \lesssim \|\mathsf a\|_{\mathrm{op}}\|a\|_2 ,
\]
where \(\mathsf a\) is the operator with row \(a\).
Indeed the change of variables of Section~\ref{sec:2.1} gives the Hilbert--Schmidt norm of \(\mathsf a\mathsf a^*\), as in Section~\ref{sec:11.2}.

Let \(L_j\) be the low-pass operator with symbol \(\chi(2^{-j}\zeta)\), where \(\chi\) is smooth, real, even, nonincreasing on the positive half-line, equal to one on \([-1,1]\) and zero outside \([-2,2]\).
At each time write
\[
 P_j=L_j-L_{j-1},\qquad b_j=2^{j/2}(\|P_jp\|_2+\|P_jF\|_2).
\]
Subscripts on \(p,F\) denote these bands.
Split the primitive as follows.
\[
 W=V+U,\quad V=\sum_j V_j,\quad U=\sum_j U_j.
\]
In \(\tfrac12\partial^{-1}(p_l' F_i)\) assign terms with \(\max(l,i)=j\) and \(|l-i|\le4\) to \(V_j\), the others to \(U_j\).
In particular summing both parts through \(j=J\) gives precisely the potential formed with \(L_Jp,L_JF\).
We have
\begin{equation}\label{eq:53}
 \begin{gathered}
 \|V_j\|_\infty+\|V_j'\|_1+2^{-j}\|V_j'\|_\infty
 \le C q_j,\quad q_j=\sum_{|l-j|\le5} b_l^2,\\
 \|U\|_{L^{4/3}L^2}\lesssim \|p\|_{L^{8/3}L^4}\|F\|_{L^{8/3}L^4}.
 \end{gathered}
\end{equation}
The first bound is Cauchy--Schwarz and Bernstein.
In the second, any subset of output indices \(j\) is allowed.
The separated products have frequency comparable to \(2^j\), so the primitive costs \(C2^{-j}\) in \(L^2\).
For the high differentiated factor use the square function of \(2^{-j}p_j'\) and the maximal function of \(F\).
For the other order use the square function of \(F_j\) and \(\sup_j 2^{-j}|(L_{j-5}p)'|\lesssim\mathsf M p\).
H\"older gives the spatial \(L^4\times L^4\to L^2\) bound and then \eqref{eq:53}.
The square function bounds follow by random signs as in Section~\ref{sec:2.2}.
For Hilbert-valued inputs one may apply the scalar bound after a second randomization in an orthonormal basis, taking fourth moments and then passing from finite sums by density.
All estimates extend by completion.
In particular
\begin{equation}\label{eq:54}
 \int\sum_j q_j\lesssim B,\quad
 \|p\|_{L^{8/3}L^4}\lesssim m^{1/4}B^{3/8} .
\end{equation}
For the last bound sum \(\min(2^{3j/4}m,2^{-j/4}\||D|^{1/2}p\|_2)\).
We use the same estimates on subintervals.

\subsection{Uniform local bounds and stability}
We record three consequences.
Their constants depend only on an upper bound for the mass and for \(B\) on the interval.
\begin{enumerate}

\item On bounded mass balls a bound on \(B\) bounds \(Y\) and gives continuation and scattering at a finite or infinite open end, respectively.
Indeed on a small \(B\) interval, \eqref{eq:15}, \eqref{eq:53} and \eqref{eq:54} bound the source by \(C\sqrt m(B+B^{3/4}Y)\).
Subdivide and absorb.
A Duhamel trace is strong at either kind of endpoint.
\item A solution with a uniform \(B\) bound tolerates a sufficiently small \(L^1L^2\) forcing error and initial \(L^2\) perturbation, with a uniform \(Y\) difference bound proportional to their size.
In particular one may compare an approximate row with an exact solution having the stated bound, in either time direction.
In fact subdivide so that the half-derivative norms of both products and the \(L^4L^\infty\) norm are small on each piece.
The number is bounded by \eqref{eq:15}, \eqref{eq:53} and \eqref{eq:54}.
In a small \(Y\)-ball, replacing factors one at a time in the comparable products leaves at least one small unchanged pair, and in the separated products use \eqref{eq:53} and interpolation with \(L^\infty L^2\).
The resulting Lipschitz constant of the source in \(Y\) is less than \(1/2\) by choosing the subdivision and ball small.
Iteration proves the assertion.
Applied around a free trajectory on a short interval this proves local existence and continuous dependence, and on the whole line gives the small data bound.
These arguments also prove that compact sets of data have a common short interval of small \(B\).
\item For a fixed solution on a bounded \(B\) window the linear propagator with potential \(W\) is unitary on \(L^2\), with \(Y\) bound for every transported row depending only on the window bound and initial norm.
Subdivide using \(\|V\|_{L^1L^\infty}+\|U\|_{L^{4/3}L^2}\), and use \eqref{eq:15} for a contraction.
Approximation or the mass identity proves unitarity.
The same bounds hold backwards.
\end{enumerate}

The row symmetries used below act by space and time translations, positive mass-preserving rescaling \(h^{-1/2}f(t/h^2,x/h)\), the boost \(e^{i\nu x-it\nu^2}f(t,x-2\nu t)\), and constant component unitaries.
Direct substitution in \eqref{eq:14} shows covariance, including the primitive at minus infinity.
All preserve the integrated quantity \eqref{eq:52} on corresponding intervals and the distance condition.
The scalar half-derivative, mixed norms and free-coordinate variation in \eqref{eq:15} have the corresponding invariance.
We take smooth approximations for identities involving the primitive, and use the bounds for \(V,U\) to pass to strong solutions.

\section{Flux through the diagonal}\label{sec:flux}

To recover the factor \(|\zeta|\) in \eqref{eq:52}, take the tensor of a transported row at two positions.
The relative coordinate moves at a speed proportional to the Fourier variable of the mean coordinate.
The flux across the diagonal therefore measures exactly the desired derivative.

Write \(X=(x+y)/2,\ z=x-y\).
For a row \(r\) transported by \(W\) put
\[
 H(x,y)=r(x)^*r(y).
\]
Its free generator in the equation \(iH_t=2\partial_X\partial_z H+\mathcal W H\) has the indicated sign, with \(\mathcal W H=W(x)H-HW(y)\).
Indeed conjugating the first factor gives \(\partial_x^2-\partial_y^2\).
After Fourier transform in \(X\) this is transport with velocity \(-2\zeta\) in \(z\).
The expectation of a self-adjoint operator is taken in the Hilbert space of square-integrable matrix kernels.
For an odd real multiplier \(a(D_X)\) use the expectation of \(-\operatorname{sgn}(z)a(D_X)\).
In Fourier coordinates this expectation is
\[
 -\int\!\!\int\operatorname{sgn}(z)a(\zeta)\|\widehat H(\zeta,z)\|^2\,d\zeta\,dz .
\]
The free derivative is
\begin{equation}\label{eq:55}
 4\int \zeta a(\zeta)\,\|\widehat{r^*r}(\zeta)\|^2\,d\zeta .
\end{equation}
The other terms are a commutator with the multiplication \(\mathcal W\) and, if there is an additional source \(E\) in the tensor equation, an error bounded by \(2\|a\|_\infty\|H\|_2\|E\|_2\).
In fact for a bounded self-adjoint multiplier \(A\) in the expectation, the potential contributes the quadratic form of \(i[\mathcal W,A]\) in the complex pairing.
A low pass without the spatial sign has zero free derivative.
These statements follow by integration on both half-lines.
They apply also to a difference of two tensors, with its diagonal difference in \eqref{eq:55}.
One may first smooth free data and Duhamel sources in each factor.
Convergence in \(Y\), \eqref{eq:15}, and \(L^1L^2\) convergence of tensor sources justify passage to the stated identities for bounded multipliers used here.
In particular the trace requires no pointwise restriction theorem for arbitrary \(L^2(\mathbb{R}^2)\).

For use with weighted sums put
\[
 m_k(t)=\langle H,P_k(D_X)H\rangle,\qquad \sum m_k=\|r\|_2^4 .
\]
For the signed bands set \(a_k(\zeta)=\operatorname{sgn}(\zeta)P_k(\zeta)\), with \(P_k(\zeta)\) denoting the symbol.
We bound the absolute commutator expectations for each \(V_j\) in \eqref{eq:53}, suppressing a bounded mass constant.

\paragraph{Band separation.} For the signed band expectation at \(k\) the bound is
\begin{equation}\label{eq:56}
 Cq_j\min\left(2^{j-k},\ \sum_l 2^{-|l-k|/2}m_l\right).
\end{equation}
The first estimate follows from the first absolute moment of the kernel and \eqref{eq:53}.
For the second, resolve \(H\) by square roots of the partition.
Between bands \(l,k\) multiplication by a function of variation at most \(Cq_j\) has norm \(\lesssim q_j 2^{-|l-k|/2}\).
At fixed \(z\), for separated bands the Fourier kernel is bounded by \(Cq_j2^{-\max(k,l)}\) by differentiating the multiplier function of \(X\), and the two bandwidths give the result.
Neighboring bands use the supremum norm.
The sign of \(z\) commutes with the bands.
Apply \(2ab\le a^2+b^2\), allowing bounded overlaps.
In particular no factor proportional to the number of bands occurs.
\paragraph{Small packet coefficients.} Define a packet coefficient at width \(2^{-k}\) by
\[
 c_k(r;\psi)=\sup_{b,\nu}\left\|\int 2^{k/2}\overline{\psi(2^k(x-b))}\,
             e^{-i\nu x}r(x)\,dx\right\| .
\]
If for every fixed unit test \(\psi\) this is at most \(\rho+o(1)\) uniformly over some indices and times in a sequence, then for those indices both the signed band and the low pass commutators are bounded by
\begin{equation}\label{eq:57}
 q_j(\omega(\rho)+o(1)),\qquad \omega(\rho)\to0 .
\end{equation}
Indeed \(\operatorname{sgn}(z)\) commutes with the potential and the multiplier in \(X\), so Cauchy--Schwarz puts it on the test side before any partial Fourier transform.
Write \(V_j(x)\) as an integral of steps of total variation \(O(q_j)\).
For a step in \(x\), transforming in \(y\) leaves the symbol \(a_k(\xi+\eta)\) or \(L_k(\xi+\eta)\) at frequency \(\eta\).
Modulation, dilation and translation reduce the commutator to that of the unit band or low pass with a half-line indicator, tensored with the identity.
The scalar commutator is Hilbert--Schmidt since its convolution kernel \(K\) before commutation satisfies \(\int |u||K(u)|^2du<\infty\).
Finite-rank approximation in the spatial variable thus requires only finitely many packet tests at each accuracy, uniformly in \(\eta\) and the step location. Conjugation just reflects the modulations and conjugates the tests.
Plancherel in \(y\) and the same argument on the other factor give \eqref{eq:57}. The low pass also admits the bound \(C q_j 2^{j-k}\).

The separated potential \(U\), by contrast, needs no packet estimate.
For \(U_{\le J-d}\) the sum of absolute commutators at \(k\ge J\), and each such low pass commutator, integrated on a bounded \(B\) window, are \(O_{\mathrm{win}}(2^{-d})\).
In fact \(\|U_j'\|_{L^{4/3}L^2}\lesssim 2^j\|p\|_{L^{8/3}L^4}^2\).
In the difference of multipliers under the translation kernel, use the derivative, put one translated row in \(L^4L^\infty\) and the other in \(L^\infty L^2\), and sum the geometric bound.
For the complementary \(U\), a weighted signed sum of bands with weights at most \(D\) costs at most \(C D\|r U_{>J-d}\|_{L^1L^2}\), by the multiplier norm.
The same holds with \(D=1\) for one low pass.

\section{\texorpdfstring{T\kern0.04em ransport}{Transport} of profiles by the common potential}\label{sec:profiles}

\subsection{\texorpdfstring{F\kern0.04em rames}{Frames} and tightness}
The example in Section~\ref{sec:11.4} rules out treating the free profiles immediately as independent nonlinear evolutions.
We need a description of a free frame that is stable under the common linear propagator.

Consider any sequence on windows of bounded \(B\), using a fixed reference time on each trajectory.
A free frame consists of width \(h_n>0\), center time \(a_n\), center position \(b_n\), and modulation \(\nu_n\).
Its free orbit of a test \(v\) is, up to a constant phase,
\begin{equation}\label{eq:58}
 \begin{gathered}
 h_n^{-1/2} e^{i\nu_n x-it\nu_n^2}
 (S(s)v)(y),\\ s=(t-a_n)/h_n^2,\quad
 y=(x-b_n-2\nu_n(t-a_n))/h_n .
 \end{gathered}
\end{equation}
Frames are equivalent if the change between their free data, modulo constant phase, has relatively compact parameters.
Explicitly their widths have bounded ratio both ways, normalized frequency differences and time differences are bounded, and the centers at one center time differ by a bounded number of widths.
Pass to subsequences so that inequivalent parameters escape.
Inner products between fixed scalar tests in escaping frames tend to zero by dilation, separation in Fourier space, free dispersion, or translation, in that order.
Products of two fixed free tests in such frames tend to zero in \(L^{8/3}L^4\).
To see the latter approximate in \(L^{16/3}L^8\) by bounded compact spacetime functions in the respective coordinates.
Unequal widths give a positive power of the width ratio by the shorter time and smaller spatial support.
Comparable widths with diverging relative velocities have a vanishing overlap time, and the other separations give disjoint supports.

Call a family spatially tight in a frame if after undoing \eqref{eq:58}, including the free time, it can be approximated uniformly in \(L^2\) by a fixed finite set of spatial basis functions with bounded vector coefficients, to every precision.
This is equivalent to joint spatial and frequency tightness in the pulled-back coordinates by the compactness of a spatial cutoff times a frequency cutoff.
It is also compactness modulo component unitaries, since the Gram matrices of finitely many bounded vectors are precompact.

\begin{lemma}[Transport of spatial tightness]\label{lem:transport} The common linear propagator of Section~\ref{sec:row} preserves this property, uniformly over any bounded \(B\) window, in both directions, including when one starts at a varying time in that window.
\end{lemma}

\begin{proof}
Work in the frame variables, where the norms of the potential in \eqref{eq:53}--\eqref{eq:54} are invariant.
A family tight in free coordinates with bounded \(Y\) can be approximated in \(L^4L^\infty\) and \(L^{16/3}L^8\) by a bounded number of free pieces with tight data.
Partition by the variation of the free data, at most the \(L^1L^2\) source norm, into pieces of variation \(\delta\).
The fourth powers of the errors sum to \(O((1+Y/\delta)\delta^4)\) by \eqref{eq:15}, and interpolation gives the other assertion.
Thus either norm has uniformly small tails outside a large bounded time and spatial box in the frame.
Interval restrictions on the free pieces are harmless.

Iterate the linear Duhamel equation on intervals where \eqref{eq:53} gives a contraction.
The \(V\) contribution preserves tightness in free coordinates.
Indeed \(S(-s)A(x)S(s)\) sends tight data to tight data uniformly in \(s\) for matrices with supremum and total variation at most one.
For bounded \(s\) use spatial tails and translation continuity on smooth test functions, using \(\|A(\cdot+u)-A\|_1\le |u|\) for the varying part.
For large \(|s|\) factor the free kernel into the input chirp \(e^{ix^2/(4s)}\), Fourier transform, rescaling by \(2s\), and the output chirp.
Only a rescaled or reflected multiplier remains between the Fourier transforms.
The same tightness argument applies.
Integrating these bounds against the variation and supremum norm preserves approximation by a common finite spatial subspace.

For \(U\), outside a fixed box use the small \(L^4L^\infty\) tails of the iterate.
On the box its product with \(U\) is bounded in \(L^1L^2\) and is uniformly integrable in time in that norm.
Indeed approximate the iterate in \(L^4L^\infty\) by the free pieces just described with smooth bounded test functions.
The products of the approximants with \(U\) are bounded in \(L^{4/3}L^2\) there.
Their free integrals are spatially tight in free coordinates.
For the high frequency part of the adjoint integral, local smoothing on a fixed box gives an \(O(R^{-1/2})\) bound in \(L^2_{s,y}\) for free unit data at frequencies above \(R\), by time Plancherel on each half of the parabola.
Interpolating with \(L^\infty_sL^2_y\) gives \(O(R^{-1/4})\) in \(L^4_sL^2_y\).
For bounded frequencies the integral kernel from a bounded box to a bounded Fourier interval is approximable by finite spatial rank, uniformly also for time restrictions.
This proves the required tightness.
Picard convergence and finite subdivision complete the proof.
\end{proof}

\subsection{The scalar inverse estimate}\label{sec:inverse}
We need the scalar, one-dimensional consequence of the linear profile theorem of Carles and Keraani~\cite[Theorem~1.4 in the preprint]{CK} (with time rescaled for \(S(t)\)).
We give the proof to identify the tests that survive passage to infinitely many components.

\begin{lemma}\label{lem:inverse}
Let \(a_n\) be bounded in \(L^2(\mathbb{R})\) and scalar.
If the data tend weakly to zero after pullback by every sequence of free frames \eqref{eq:58} at a fixed reference time, then
\(\|S(t)a_n\|_{L^6_{t,x}}\to0\).
\end{lemma}
\begin{proof}
By time translation the reference time is zero.
For \(u=S(t)a\), let \(u_I\) be the restriction to a dyadic spatial frequency interval \(I\), of length \(d=|I|\). Set
\[
 A=\sup_I d^{-1/2}\|u_I\|_\infty,\qquad
 b_I=d^{-1/10}\|\widehat a\|_{L^{5/3}(I)},\qquad L=\|a\|_2 .
\]
A nonvanishing \(A\) along a subsequence gives a nonzero frame test.
Indeed \(d^{-1/2}u_I(t,x)\) pairs the data, up to a universal constant, with the unit vector of Fourier transform
\(d^{-1/2}\mathbf{1}_I(\xi)e^{it\xi^2-ix\xi}\).
It is a translation, modulation, dilation and free time shift of the fixed test with Fourier transform \(\mathbf{1}_{[0,1]}\), up to constant phase.

Write \(I\sim J\) for dyadic intervals of the same length that are nonadjacent and disjoint and whose parents are adjacent.
They partition the pairs of distinct frequencies up to null sets, with boundedly many partners per interval.
In particular \(|\xi-\eta|\asymp d\) for \((\xi,\eta)\in I\times J\).
We claim
\[
 \|u\|_6^3=\|u^2\|_3^{3/2}
 \lesssim\sum_{I\sim J}\|u_Iu_J\|_3^{3/2}.
\]
For the spacetime frequency \((\sigma,\tau)=(\xi+\eta,-\xi^2-\eta^2)\) let \(c\) be the midpoint of the two interval centers.
The support of the product lies where
\[
 |(\sigma-2c)/d|\le1,\qquad
 (-\tau-\sigma^2/2)/d^2=(\xi-\eta)^2/(2d^2)\in[1/2,8].
\]
Insert a smooth cutoff equal to one there and supported where the first bound is \(2\) and the second interval is \([1/4,16]\).
These cutoffs have bounded overlap, since the second condition fixes \(d\) up to a bounded factor and the first then restricts the centers.
Their convolution kernels have uniformly bounded \(L^1\) norms.
In fact the cutoffs are fixed smooth functions of the affine variables
\[
 (\sigma-2c)/d,\qquad (-\tau-2c\sigma+2c^2)/d^2 .
\]
The sum of the cutoff operators on separate inputs maps \(\ell^2(L^2)\) to \(L^2\) by Plancherel and \(\ell^1(L^\infty)\) to \(L^\infty\) by the kernel bound.
Interpolation gives \(\ell^{3/2}(L^3)\) to \(L^3\), proving the claim for finite sums.
The bounds below allow passage to the limit.
For smooth data the distributional identity for the sum follows from the frequency partition, and density suffices for general data.

By Hausdorff--Young and the Jacobian \(2|\xi-\eta|\) on each such rectangle,
\[
 \|u_Iu_J\|_{5/2}\lesssim d^{-2/5}
 \|\widehat a\|_{L^{5/3}(I)}\|\widehat a\|_{L^{5/3}(J)}.
\]
Interpolate with \(\|u_Iu_J\|_\infty\le d A^2\).
This gives \(\|u_Iu_J\|_3\lesssim A^{1/3}(b_I b_J)^{5/6}\).
Consequently
\[
 \|u\|_6^3\lesssim A^{1/2}\sum_I b_I^{5/2}
 \lesssim A^{1/2} L^{5/2}.
\]
For the last inequality let \(H=(\mathsf M|\widehat a|^{5/3})^{3/5}\), where \(\mathsf M\) is the maximal function of Section~\ref{sec:2.1}.
For \(\xi\in I\), \(b_I\lesssim\min(L,d^{1/2}H(\xi))\).
The sum of \(b_I^{5/2}/d\) over the intervals containing \(\xi\) is at most \(C L^{1/2}H(\xi)^2\) by geometric summation on the two sides of \(d^{1/2}H=L\).
Integrate and use the \(L^{6/5}\) maximal bound.
Since the frame hypothesis forces \(A\to0\), the proof is complete.
\end{proof}

\subsection{Extraction and propagation of the remainder}
At the reference time extract orthogonal free frames, with masses \(m_i>0\).
More precisely the data in frame \(i\) are fixed Hilbert-valued \(L^2\) functions up to component isometries, and the remainder has vanishing tests in each extracted frame.
To construct them, take a frame approaching at least half the supremal extractable norm.
For a countable spatial orthonormal basis, take limits of all Gram matrices of the coefficient vectors and align them by component unitaries up to errors tending to zero on each finite list.
For a finite list the positive square root of its Gram matrix gives a canonical realization in a fixed finite-dimensional space and is continuous even when the rank drops.
An isometry on the finite span extends to a unitary in a common infinite-dimensional space.
A diagonal choice lets the list lengths tend to infinity.
The limiting vectors have square sum bounded by the mass.
Subtract their reconstruction in the original coordinates.
Every fixed spatial coefficient in that frame of the remainder now tends to zero in vector norm.
Escaping frames have vanishing tests against this reconstruction by finite approximation.
This gives Pythagoras at each finite stage and \(\sum m_i\le\lim\|f_n\|_2^2\).
The supremum of further extractable norms tends to zero.
Equivalently the extraction can be done on successive subsequences with a diagonal choice testing a countable dense set of spatial tests.
If the supremum is zero, stop.

Transport each extracted datum by the common propagator, writing \(g_i\) for the result and \(r_J=f-\sum_{i\le J}g_i\) for the remainder.
We usually suppress the sequence index \(n\).
On a common subsequence all ratios \(h_{i,n}/h_{j,n}\) converge in \([0,\infty]\), including those involving arbitrarily small profiles.
There are only countably many pairs, so the same diagonal choice covers all bounded windows with integer endpoints.

\paragraph{Moving tests and the remainder.} By Lemma~\ref{lem:transport} each \(g_i\) is uniformly tight in free coordinates.
The remainder still has vanishing coefficients in each extracted frame, even at varying times.
Indeed, test a nonzero coefficient against its unit component direction. By unitarity and the lemma the pulled-back test is tight, hence approximable in a fixed finite spatial subspace with bounded vector coefficients.
The remainder annihilates each basis test in vector norm, and its mass controls the approximation error.

After subtracting any fixed finite list, consider a sequence of frames escaping all remaining profiles of mass above \(\tau\).
For each fixed spatial unit test the coefficient in these frames has norm at most \(\sqrt\tau+o(1)\).
Only a profile in its own equivalence class can contribute, at most its \(L^2\) norm by unitarity; the supremum of further extractable norms tends to zero.

These tests imply that \(r_J\) vanishes in \(L^6_{t,x}\) and \(L^{16/3}L^8\) as \(n\to\infty\), then \(J\to\infty\).
For the free evolution with scalar data this is Lemma~\ref{lem:inverse}.
The Hilbert extension follows by taking the finitely many singular components above a small fixed singular value.
The scalar coefficient functions in these finitely many orthogonal component directions have vanishing frame tests, even for varying directions, by the vector norm bound.
For the rest use the improved free scalar contraction estimate of Section~\ref{sec:row} and \(\|p\|_3^3\lesssim\|p\|_1\||D|^{1/2}p\|_2^2\) in space, by the same band summation as \eqref{eq:54}.
For initial row \(a\) this bounds \(\|S(t)a\|_6^6\) by \(C\|a\|_2^4\|\mathsf a\|_{\mathrm{op}}^2\).
For transported remainders, partition into free pieces of variation \(\delta\) as above.
Each initial free piece has vanishing tests by backwards transport, and the sixth powers of the errors sum to \(O((1+Y/\delta)\delta^6)\).
Interpolation with the bounded \(L^4L^\infty\) norm gives the second assertion.

\paragraph{Local convergence.} The other summands, including the entire complement \(f-g_i\), converge to zero in local spacetime \(L^2\) in frame \(i\) on bounded normalized boxes.
One proof for the complement uses the same piece approximation.
For free data with all fixed spatial coefficients vanishing, high frequencies are uniformly small there by local smoothing, and the bounded frequency restriction is compact in the spatial variable.
The free piece errors in \(L^\infty L^2\) are \(O(\delta)\) on the whole box.
Throughout, functions are restricted to the window in question.

\paragraph{Density products.} By the free product estimate following \eqref{eq:58} and the remainder bound, \(p,F\) are sums of the individual densities up to an error tending to zero in \(L^{8/3}L^4\) in the iterated limit.
Consequently \(U(f)\) is the sum of \(U(g_i)\) up to an error tending to zero in \(L^{4/3}L^2\), also for arbitrary common truncations of its output indices.
To check cross terms of the bilinear map in \eqref{eq:53}, approximate each of the two densities in its own coordinates by a finite list of smooth spatially decaying functions restricted to time pieces, with frequency support in a fixed annulus there.
Such approximation follows from the free-piece argument, with low and high spatial Fourier tails removed in \(L^{8/3}L^4\).
For unequal scales the mixed time norms of their product gain a positive power of the smaller time width on the common support.
For example, the bounded approximants to densities of widths \(h\le H\) have size \(O(h^{-1})\) and \(O(H^{-1})\) on boxes of space and time sizes \(O(h),O(h^2)\) and \(O(H),O(H^2)\).
The \(L^{4/3}L^2\) product bound is then \(O(h/H)\).
The derivative and primitive on separated bands cost at most a constant together.
For comparable scales the finitely many band products vanish by spatial or temporal separation, including the shrinking overlap time for distinct velocities.
The primitive on separated bands is a rescaled integrable kernel.
The constants for these approximations may depend on the fixed window and the finite list.

For fixed \(i\), \(U(g_i)\) is thus approximable in \(L^{4/3}L^2\) by bounded functions supported on normalized boxes, uniformly under band truncation.
Consequently \((f-g_i)U(g_i)\to0\) in \(L^1L^2\) as \(n\to\infty\) alone.
On the box the bound is the supremum of the approximant times the square root of the time length times the local spacetime \(L^2\) norm of the complement; the error costs its bounded \(L^4L^\infty\) norm times the approximation error.
Likewise \(g_i U(g_j)\to0\) for fixed \(j\ne i\), now in frame \(j\).
For \(g_i(U(f)-U(g_i))\to0\) we first sum over a finite list, then use the iterated remainder bound. No summability of the individual errors is required.

These arguments require no convergence of the component rotations as functions of time.
In particular a free packet at very large normalized time can still carry its full mass while all its fixed-scale instantaneous packet coefficients tend to zero.
For this last assertion, after undoing the scaling in \eqref{eq:58}, a test much wider than the natural width has a narrow Fourier support, a much narrower test has small pairing by dispersion on smooth free data, and comparable widths also use dispersion.
Uniformity follows by tight approximation.

\section{Flux above a moving frequency cutoff}\label{sec:high}

We estimate the diagonal flux above a relative frequency scale \(K_n\).
A delayed weight will charge interactions to the mass initially present in lower bands, without a loss proportional to the number of scales.
Measure time from a reference point \(t_*\) by
\[
 s_B(t)=\int_{t_*}^t\!\int |\zeta|\,\|\widehat F(v,\zeta)\|^2\,d\zeta\,dv .
\]
All limiting arguments in this section start on fixed finite intervals of \(s_B\), called windows.
The constants in Lemma~\ref{lem:transport} can depend on the window.
Our goal is an estimate independent of its length.

For \(K_n>0\) let \(J=\lfloor\log_2 K_n\rfloor+L\), now a band index, not a profile count.
For each cutoff sequence we pass to a common subsequence on which \(h_{i,n}K_n\to\kappa_i\in[0,\infty]\) for every profile and the unweighted band integrals for \(f\) converge for integer offsets and rational endpoints.
This is again a countable diagonal choice; further cutoffs leave earlier limits unchanged.
A superscript \(+\) denotes the limit over \(k\ge J\), first along the sequence, then as \(L\to\infty\).
For example put
\[
 B^+_K(f)=\lim_{L\to\infty}\lim_n\int\sum_{k\ge J}
    d_k(f)\,dt,\qquad
 d_k(f)=\int |\zeta|P_k(\zeta)\|\widehat F(\zeta)\|^2d\zeta .
\]
One can use upper limits for estimates on other terms.
The measures for \(f\) are bounded by Lebesgue measure in \(s_B\), so this defines an additive continuous quantity on all finite parameter intervals, independently of endpoint approximation.
A fixed number of bands about \(J\) has vanishing integral in the successive limits.
Indeed for each fixed offset the band integral has a limit, and the sum of the limits over all offsets is bounded by the window length by Fatou's lemma.
The same assertion holds for nonnegative band energies with uniformly bounded sums on the window, after diagonalization.
Dependence of \(K_n\) on the sequence is allowed.

We need a weighted version of the inequality for \(p\).
For increasing weights \(1\le w_k\le D\) with adjacent ratio at most \(2^{1/4}\),
\begin{equation}\label{eq:59}
 \sum_j w_j q_j(f)\le C\sum_k w_k d_k(f).
\end{equation}
Indeed
\[
 2^j\|P_j p\|_2^2
 \lesssim 2^j\int |K_j(u)|\|F(\cdot-u)-F\|_2^2du
 \lesssim\sum_k 2^{-|j-k|}d_k(f),
\]
where \(K_j\) is the band kernel.
The two inequalities follow from its zero integral and \(|p(x)-p(y)|\le\|F(x)-F(y)\|\), then Plancherel.
The matrix estimate is immediate.
The same weighted estimate restricted to the high part holds up to an error vanishing in the successive limits, by truncating the geometric tails first.
In particular \(\int\sum^+ q_j\lesssim B^+_K(f)\).
All uniform constants in this section may depend on a fixed upper bound for the row mass.

\subsection{Small profiles in the separated potential}\label{sec:small}

Suppose a finite list of transported profiles has already been removed, and call the remaining transported row \(r\).
On a ray of the \(s_B\) parameter, called the tail, suppose every unremoved profile of mass larger than \(\tau\) is either inactive (its normalized time escapes to infinity uniformly on each finite window) or has \(\kappa_i>0\).
Write \(h_i\) for the sequence \(h_{i,n}\).
Then \eqref{eq:57} holds for \(r\) at high indices with \(\rho=\sqrt\tau\) in the successive limits, by Section~\ref{sec:profiles}.
More explicitly, if a fixed test violated this bound along indices with \(2^k/K_n\to\infty\), use that sequence of instantaneous tests, pulled back freely to the reference time.
It escapes every large unremoved frame, by widths or by normalized time.
Apply Lemma~\ref{lem:transport} backwards.

For any prescribed finite \(H_0\), if \(B^+_K(f)\le H_0\) on the window and \(\tau\) is sufficiently small depending on \(H_0\), then
\begin{equation}\label{eq:60}
 \limsup_{L\to\infty}\limsup_n
     \|r U_{>J-d}(f)\|_{L^1L^2}
 \le C(H_0)\,\tau^{3/2}\limsup_n\|f_n\|_2^2
\end{equation}
for any fixed \(d\).
Here there is no smallness assumption on the low part of \(B\).

To prove this, by Section~\ref{sec:profiles} only self products of unremoved profiles need be considered, first on a finite list and then in the limit.
Removed profiles multiply a row with vanishing local spacetime norm in their frame.
Inactive profiles have vanishing mixed norms.
For \(\kappa_i>0\) the high \(U\) vanishes by finite band approximation in frame \(i\), since \(2^{J-d}h_i\) tends to infinity in the successive limits.
Every remaining term has \(m_i\le\tau\) and \(\kappa_i=0\), so \(2^Jh_i\to0\) for each fixed \(L\).
Consider the intersection of the window with a normalized core \(|t-a_i|\le A h_i^2\).
There \(V_{\le J-d}\) can be replaced in the equation for \(g_i\) by its value at the moving center with an error tending to zero in \(L^1L^2\) for fixed \(L,d,A\).
Indeed on any fixed spatial tube the integral of the variation across it is \(O_{\mathrm{win}}(2^J h_i)\) times its normalized radius, by \eqref{eq:53}.
Outside the tube use tightness and the bounded integral of the supremum.
Remove that constant Hermitian matrix by a time-dependent right unitary.
Its time derivative does not enter the free estimates after this change.
The remaining \(V\) has integrated supremum at most \(C H_0+o(1)\) in the successive limits.
For \(U\) the other products vanish as in Section~\ref{sec:profiles}.
The self term on every subinterval costs
\begin{equation}\label{eq:61}
 \|g_i U(g_i)\|_{L^1L^2}
   \le C\|g_i\|_{L^4L^\infty}\|g_i\|_{L^{16/3}L^8}^4
   \le C\sqrt{m_i}\|g_i\|_{L^4L^\infty}^4.
\end{equation}
The same bound holds with a common band restriction.
Apply \eqref{eq:15} from the beginning of the core intersection to each prefix.
The resulting inequality for \(X=\|g_i\|_{L^4L^\infty}\) is
\[
 X\le C(1+H_0)\sqrt{m_i}+C\sqrt{m_i}X^4+o(1).
\]
Continuity yields \(X\le 2C(1+H_0)\sqrt{m_i}+o(1)\) for sufficiently small \(m_i\).
To interpret the limits, first fix sufficiently large \(L\) for the integrated high \(V\) bound with an extra constant one, then let \(n\) tend to infinity.
The bound is independent of \(A\), and the mixed norms outside the core vanish as \(A\to\infty\) on this fixed window.
Thus \eqref{eq:61} costs \(C(H_0)m_i^{5/2}\).
Summing first on finite lists, we obtain \eqref{eq:60} since \(\sum_{m_i\le\tau}m_i^{5/2}\le\tau^{3/2}\sum m_i\le\tau^{3/2}\lim\|f_n\|_2^2\).

\subsection{The weighted flux estimate}

The transfer from \(f\) to \(r\) requires the following comparison on finite windows, for the weights in \eqref{eq:59}:
\begin{equation}\label{eq:62}
 \int\sum_{k\ge J}w_k d_k(f)
 \le \int\sum_{k\ge J}w_k d_k(r)+D\epsilon_0+o(1).
\end{equation}
The error vanishes in the successive limits, uniformly in the weights.
Initially \(r=f\); after removals we need the comparison only on the prefixes specified in the lemma.

\begin{lemma}[Bound above the cutoff]\label{lem:high}
There exist \(H_0<\infty\) and \(\tau>0\), depending only on the mass bound, such that \(B_K^+(f)\le H_0\) on the whole tail.
Assume the large-profile hypothesis of Section~\ref{sec:small} and \eqref{eq:62} with \(\epsilon_0\le1\) on every window starting at the left end of the tail for which \(B_K^+(f)\le H_0\).
\end{lemma}

\begin{proof}
We prove an improvement when \(B^+_K(f)\le H_0\).
Let \(t_0\) be the starting time and set \(M_l=m_l(t_0)\) for the tensor of \(r\).
Denote a bound for \(\sum_l M_l\) by \(P\).
For \(A>0\), an integer delay \(R>0\) and an integer ramp length \(T>0\), set
\[
 w_k=\prod_l(1+A M_l)^{\phi(k-l)},\quad
 \phi(u)=\min(1,\max(0,(u-R)/T)),\qquad D=e^{AP}.
\]
Since \(\log(1+u)\le u\) for \(u\ge0\), we have \(1\le w_k\le D\) and \(0\le\log(w_{k+1}/w_k)\le AP/T\).
Thus \(T\ge4AP/\log 2+1\) ensures admissibility in \eqref{eq:59}.
The delay gives the stronger summation bound
\begin{equation}\label{eq:63}
 \sum_{l\le j-R-T} w_{l+R} M_l\le w_j/A.
\end{equation}
Indeed \(w_{l+R}\le\prod_{v<l}(1+A M_v)\), and multiplication by \(AM_l\) gives the increment of the latter partial product.
Summing through \(l=j-R-T\) telescopes to at most \(w_j-1\).
No smallness of individual atoms is needed.

\paragraph{Cumulative frequency masses.}
For every high cutoff \(k\ge J-R-2\), the cumulative masses \(\sum_{l\le k}m_l(t)\) differ from the initial ones uniformly on the window by at most
\begin{equation}\label{eq:64}
 \delta=C H_0\omega(\sqrt\tau)+C(H_0)\tau^{3/2}+o(1).
\end{equation}
Indeed the unsigned low pass has zero free flux by Section~\ref{sec:flux}.
For \(V_{>J-d}\) the small packet coefficients in \eqref{eq:57} and the summation in \eqref{eq:59} give the first term; for \(U_{>J-d}\) the source bound \eqref{eq:60} gives the second.
The lower bands cost \(O_{\mathrm{win}}(2^{R-d})\) by Section~\ref{sec:flux}. This vanishes as \(d\to\infty\) \emph{after} the high limits on the fixed window.
The bounds hold for every prefix because all right sides use absolute estimates on the full window.
In particular an increasing weight bounded by \(D\) summed against \(m_l(t)-M_l\) over any subinterval of these indices costs at most \(3D\delta\) by summation by parts.

\paragraph{Summation of the signed errors.}
For fixed \(j\) sum the signed band errors of \(V_j\) over \(k\ge J\), with weights \(w_k\).
For \(k>j+R\) the first bound in \eqref{eq:56} costs \(CD2^{-R}q_j\).
For \(j-2R-T<k\le j+R\) use \eqref{eq:57}, at cost \(CD(3R+T+1)(\omega(\sqrt\tau)+o(1))q_j\).
In the remaining range use the second bound in \eqref{eq:56}.
The terms \(|l-k|>R\) cost at most \(CDP2^{-R/2}q_j\), by summing first over \(k\) for fixed \(l\).
For \(|l-k|\le R\), sum the geometric kernel, bound \(w_k\) by \(w_{l+R}\), and use \eqref{eq:64} and \eqref{eq:63} on \(J-R\le l\le j-R-T\).
The cost is at most
\[
 C q_j(w_j/A+3D\delta).
\]
For \(j\) below the high range use the geometric leakage \(CD2^{j-J}q_j\), which vanishes in the successive limits after summation over \(j<J\).
Thus \eqref{eq:55}, \eqref{eq:59}, \eqref{eq:60} and \eqref{eq:62} give, writing \(E=\int\sum_{k\ge J} w_k d_k(f)\),
\begin{equation}\label{eq:65}
 \begin{aligned}
 E&\le CD(1+P)+DC(H_0)\tau^{3/2}+o(1)\\
  &\quad+C\big[A^{-1}+D(1+P)2^{-R/2}\\
  &\hspace{4em}{}+D(3R+T+1)\omega(\sqrt\tau)+D\delta\big]E .
 \end{aligned}
\end{equation}
All constants outside the explicit dependencies are independent of the window.
The \(U\) error is estimated for the whole signed multiplier, without summing absolute values of its high bands.
Boundary expectations are bounded by \(D P\).
In \eqref{eq:65} one can equivalently take upper limits of the inequalities after bringing the small multiple of \(E\) to the left.

First \(A\) fixes \(D\); taking \(A\) large and then \(R\) large makes the first two coefficient terms together less than \(1/4\).
With \(T\) as above we fix \(H_0>8CD(1+P)+8\) \emph{before} decreasing \(\tau\).
By \eqref{eq:64} we can then ensure \eqref{eq:60}, make the remaining coefficient terms together less than \(1/4\) in the limit and have \(DC(H_0)\tau^{3/2}\le1\).

On each fixed prefix the limits are \(n\to\infty\), then \(L\to\infty\), then \(d\to\infty\).
The last limit removes the window-dependent leakage. Since \(w_k\ge1\), absorption in \eqref{eq:65} gives \(B_K^+(f)\le2[CD(1+P)+1]<H_0/2\).
Only now do we extend the prefix: continuity in its right endpoint rules out a first value \(H_0\).
The use of cumulative masses in \eqref{eq:64} is essential; summing \eqref{eq:57} over arbitrarily many bands would give no estimate.
\end{proof}

\section{Compactness at the first failing mass}\label{sec:compact}

We explain why the high estimate gives compactness despite the persistence of nonlocal interactions.
Suppose the bound of Theorem~\ref{thm:row} first fails at a mass \(m_*>0\), meaning that all strictly smaller mass bounds have uniform estimates while solutions with masses tending to \(m_*\) have arbitrarily large \(B\).
Initially use the infimum of failing mass bounds below \(m_c\), if there are any.
Once they are excluded take \(m_*=m_c\) for a failure in the endpoint class with a fixed rank distance.
Small data give positivity.
All arguments can be applied on compact intervals of existence.

Splitting each large \(B\) integral in half gives a reference time with \(B\) tending to infinity on both sides. We extract profiles as in Section~\ref{sec:profiles}.
Assume for contradiction that no profile has full limiting mass.
There is then a fixed gap below \(m_*\) for every individual profile by summability.
After passing to a subsequence we may write \(t=t_n(s_B)\) on the positive side for \(0\le s_B\le n\).
This parameter is strictly increasing for a nonzero solution, since a spatially constant integrable density must vanish.
All limits are taken diagonally on bounded windows.

Only finitely many profiles have mass larger than the \(\tau\) of Lemma~\ref{lem:high}.
For each, the scaled times \((t_n(s_B)-a_i)/h_i^2\) are increasing and, on a further subsequence, converge in the extended line at rational parameter times.
On a sufficiently late common tail, each of the finitely many profiles is either inactive on every fixed compact window, or has bounded normalized times there.
This follows by trapping between rational endpoints, since the set of finite normalized times is an interval, possibly empty or a singleton.
We call the latter, persistently bounded case active.
The width ratios of Section~\ref{sec:profiles} order the active large profiles by decreasing bandwidth, with finite positive ratios defining a group.
For each group take \(K_n=h_{i,n}^{-1}\) for a representative. Thus \(h_{j,n}K_n\) has a limit for every \(j\), not just the large profiles.
At the fastest group all active large profiles have positive limiting product. Since \(r=f\), \eqref{eq:62} is automatic and Lemma~\ref{lem:high} bounds \(B^+_K(f)\) on the tail.
We explain how to pass this bound to the next group.

\subsection{Comparison with the autonomous equation}
Fix a member \(g_i\) of the current group and a finite window. Put \(W=W(f)\), \(W_i=W(g_i)\).
First restrict both input indices of the potentials to \(j\le J\).
At fixed \(L\) the smoothed densities and their first derivatives are uniformly bounded in frame \(i\); their differences tend to zero locally in \(L^1_tL^\infty_x\) by local convergence of the complement, bounded mass and kernel decay.
Integrating the difference of the low potential derivatives from the moving center leaves a Hermitian matrix \(C(t)\) plus a vanishing error on each fixed tube.
The fixed normalized cutoff and bounded normalized time give integrated supremum bounds, so tightness extends this comparison to multiplication by \(g_i\) on the whole line.
For the right unitary solving \(iD_t=C(t)D\) we have
\[
 i(g_i D)_t + (g_i D)_{xx} + (g_i D)(D^*(W - C(t))D) = 0 .
\]
Since \(W(g_iD)=D^*W_iD\), the source in the autonomous equation is \(g_i(W_i+C-W)D\).
The high \(V(f)\) costs at most \(C\sqrt{m_i} B_K^+(f)\) in \(L^1L^2\) by \eqref{eq:59}; the high \(U(f)\) acting on \(g_i\) vanishes by the product estimates of Section~\ref{sec:profiles}.

The high part of \(W_i\) itself vanishes, even for \(V\): both density half derivatives are tight at high frequencies in frame \(i\).
Indeed, approximation by free pieces of variation \(\delta\) costs \(O((1+Y/\delta)\delta^2)\) in summed squared product errors by \eqref{eq:15}.
For fixed \(\delta\) we truncate the tight free data of the finite list in frequency and apply \eqref{eq:15} again, then let \(\delta\downarrow0\).
Thus, with the tube chosen at fixed \(L\), the limiting source norm after rotation is at most \(C\sqrt{m_i} B_K^+(f)\) as \(n\to\infty\) and then \(L\to\infty\).

The finite high integral is arbitrarily small on every sufficiently late window.
The autonomous solution starting with the rotated left endpoint has a uniform bound: its mass is eventually below a fixed cap strictly between the largest \(m_i\) and \(m_*\).
Stability in Section~\ref{sec:row} and invariance of \(B\) under component rotations therefore bound the limiting \(B(g_i)\) from a common late point to any finite endpoint, independently of that endpoint.
For the finite list we pass to limits of \(B(g_i)\) on all integer windows.
By additivity these limits have finite total on the tail. In particular, for integer \(s_0\) sufficiently large,
\[
 \beta_i(s_0)=\sup_{b\in\mathbb N,\ b>s_0}\lim_n B(g_i;[s_0,b])\longrightarrow0
 \quad(s_0\to\infty),
\]
where intervals in \(s_B\) stand for their images under \(t_n\).

\subsection{Removing a group of comparable widths}
Let \(\mathcal R\) be the finite set of profiles removed through the current group, \(r=f-\sum_{i\in\mathcal R}g_i\), and \(K'_n\) the bandwidth of its slowest group.
For the next cutoff \(K_n=o(K'_n)\) fix a finite prefix \(I=[s_0,b]\) with \(B_K^+(f;I)\le H_0\).
For fixed \(D\) and weights as in \eqref{eq:59}, write \(F_a=a^*a\) and \(E_w(a)=\int_I\sum_{k\ge J}w_k d_k(a)\,dt\).
Split at \(J'=\lfloor\log_2 K'_n\rfloor+N\), initially with \(L,N\) fixed, so \(J<J'\) eventually.
Above this split we drop the nonnegative contribution of \(r\): the difference costs at most \(D\int_I\sum_{k\ge J'} d_k(f)\,dt\).

On \(J\le k<J'\), let \(\mathcal H\) be the spacetime seminorm with squared multiplier \(\sum_{J\le k<J'}w_k|\zeta|P_k(\zeta)\).
Here we retain coefficient one by subtracting squares:
\[
 \|F_f\|_{\mathcal H}^2-\|F_r\|_{\mathcal H}^2
 \le 2\|F_f\|_{\mathcal H}\|F_f-F_r\|_{\mathcal H}.
\]
Every mixed term in \(F_f-F_r\) tends to zero in this seminorm for fixed \(N\).
Indeed, in frame \(i\in\mathcal R\) the time interval is bounded and \(2^{J'}h_i=O_N(1)\).
The product of \(g_i\) with \(r\) or with another removed profile tends to zero in \(L^2_tL^1_x\) there: on a fixed tube this follows from local spacetime convergence of the other factor, and outside from tightness of \(g_i\) and bounded mass.
The common phase cancels in the product. Since densities scale as \(h_i^{-1}\) and time as \(h_i^2\), the squared symbol in normalized coordinates is \(\sum_{J\le k<J'}w_k|\eta|P_k(\eta/h_i)\).
By Plancherel the multiplier thus maps \(L^1_x\) to \(L^2_x\) with norm \(O(\sqrt D\,2^{J'}h_i)\).

The first norm on the right is at most \(\sqrt{D H_0}\) in the successive upper limits.
Each pure removed density costs at most \(\sqrt{D\beta_i(s_0)}\) in the second, by enlarging \(b\) to an integer.
Taking \(n\to\infty\), then \(L\to\infty\), and only then \(N\to\infty\) in the upper range gives
\[
 \limsup_{L\to\infty}\limsup_n\sup_w\big(E_w(f)-E_w(r)\big)
 \le D\left[B_{K'}^+(f;I)+2\sqrt{H_0}\sum_{i\in\mathcal R}\sqrt{\beta_i(s_0)}\right].
\]
No estimate of mixed products above \(J'\) enters. The old high integral has finite total, so a single late \(s_0\) makes the bracket at most one for every such prefix.
This proves \eqref{eq:62} uniformly in the admissible weights. Lemma~\ref{lem:high} now extends the bound to the new tail, and the induction has only finitely many groups.

After the last removal, absolute continuity for each trajectory allows \(K_n\downarrow0\) so small that the integral below \(2^nK_n\) on the first \(n\) parameter units is less than \(1/n\), with \(K_n=o(K'_n)\) if there was a previous group.
We again take the scale subsequence of Section~\ref{sec:high} for all remaining profiles.
On every fixed window the high integral now equals its entire parameter length, contradicting Lemma~\ref{lem:high}.
If there was no active large profile initially, this last argument applies directly with \(r=f\).

\paragraph{The surviving profile.}
Thus one profile has full mass.
Its normalized reference time is bounded.
Otherwise in the direction away from its free center its entire free half-derivative and Strichartz norms tend to zero by \eqref{eq:15} and absolute continuity for fixed free data.
The local contraction then works on that whole ray, contradicting the two large sides.
We have proved the following sequential compactness statement:
\begin{equation}\label{eq:66}
 \begin{gathered}
 m_n\to m_*,\quad B_n\to\infty\text{ on both sides of the reference time}\\
 \Longrightarrow\quad \text{strong subsequential convergence of the data modulo}\\
 \text{translation, scaling, modulation and constant component isometries.}
 \end{gathered}
\end{equation}
At the endpoint we require the fixed distance condition on the sequence.
No profile comparison at the critical mass was used.

\section{\texorpdfstring{T\kern0.04em runcating}{Truncating} the row and controlling the density error}\label{sec:cut}

Compactness in \eqref{eq:66} localizes mass, not its derivative. To apply the action of Section~\ref{sec:10} we truncate the row.
Even at low frequencies its density can differ from the truncated density of the original row.
We control this error by applying the diagonal flux identity to a difference of tensors.

\subsection{A truncated quadratic form}
On a compact time interval \([t_1,t_2]\), \(R=2^J\) is now an absolute frequency cutoff on \(f\), not a delay.
Write \(g=L_J f,\ P=gg^*,\ G=g^*g,\ p_0=L_J p,\ F_0=L_JF\).
Thus \(P,G\) are densities, not the quartic functional and the frame map; the subscript \(0\) denotes the entire low pass.
Define
\[
 Q_R=\int\!\int \min(|\zeta|^2,R|\zeta|)\|\widehat F(\zeta)\|^2\,d\zeta\,dt,
 \qquad \alpha=\sup_t\|f-g\|_2.
\]
We write \(Q_R(A)\) for the same quadratic form on another density.
The comparison \(Q_R(p)\lesssim Q_R\) follows by using the positive difference kernel \(R\mathbf{1}_{|y|\le 1/R}/|y|^2\), whose symbol is comparable to the indicated minimum by scaling.
This avoids a logarithmic loss at the full derivative.
In particular, for
\[
 W_0=\tfrac12\partial^{-1}(p_0' F_0),\qquad W_1=W-W_0,
\]
one has
\begin{equation}\label{eq:67}
 \begin{split}
 \int(\|p_0'\|_2^2+\|F_0'\|_2^2)\,dt&\lesssim Q_R,\\
 \int \sup_y\|f(\cdot) W_0'(\cdot+y)\|_2\,dt&\lesssim Q_R,\\
 \int \sup_y\|f(\cdot) W_1(\cdot+y)\|_2\,dt&\lesssim Q_R/R.
 \end{split}
\end{equation}
The second and third bounds hold for \(g\) as well, by convolution.
We include details since estimating the derivative of each low band separately here could cost the number of scales.

Let \(A_j=2^j\sup_b\int_{|x-b|\le 2^{-j}} p(x)dx\).
For a function \(v\) of bandwidth \(C2^j\),
\[
 \sup_y\||f(\cdot)|\,\|v(\cdot+y)\|\|_2\lesssim A_j^{1/2}\|v\|_2 .
\]
Indeed Cauchy--Schwarz against a reproducing kernel reduces the bound to a summable series of translates of the local mass.
A nonnegative band-limited Schwartz majorant of the unit interval with Fourier support in the unit ball is obtained by squaring the modulus of a sufficiently slowly varying Schwartz function.
Thus \(A_j\lesssim\|L_jp\|_\infty\).
Covering an interval of radius \(2^{5-j}\) by \(32\) intervals of radius \(2^{-j}\) gives \(A_{j-5}\le A_j\).
Hence the low factor in either separated product obeys the same local mass bound at index \(j\).
Conversely any smooth cutoff of the density or tensor at that scale has supremum \(O(A_j)\), and its derivative costs an extra \(2^j\).
In particular \(A_J^3\lesssim m\|p_0'\|_2^2\) by the one-dimensional inequality \(\|v\|_\infty^3\lesssim\|v\|_1\|v'\|_2^2\) and uniform kernel bounds.
Indeed the second integrand in \eqref{eq:67} is at most
\(C A_J^{1/2}\|p_0'\|_2\|F_0\|_\infty
 \lesssim A_J^{3/2}\|p_0'\|_2\).
This proves the second estimate of \eqref{eq:67}.

For \(j>J\), write \(c_j=\|P_jp\|_\infty\lesssim\min(b_j,2^j m)\).
Since \(A_j\lesssim\|p_0\|_\infty+\sum_{J<l\le j}c_l\), discrete convolution by \(2^{-d/3}\mathbf{1}_{d\ge0}\) in \(\ell^3\) gives
\[
 \sum_{j>J}2^{-j}A_j^3
 \lesssim R^{-1}\|p_0\|_\infty^3+\sum_{j>J}2^{-j}c_j^3
 \lesssim R^{-1}m\|p_0'\|_2^2+m\sum_{j>J} b_j^2 .
\]
Moreover \(\|U_j\|_2\lesssim 2^{-j/2} b_j A_j\) by the high band primitive and the low cutoff bounds.
The reproducing kernel inequality bounds the contribution of \(U_j\) by \(C2^{-j/2}b_j A_j^{3/2}\).
The preceding display permits summation by Cauchy--Schwarz in \(j,t\), while \eqref{eq:53} controls \(V_j\) directly.
In both cases \(\int\sum_{j\ge J-5}b_j^2\lesssim Q_R/R\) gives the last bound in \eqref{eq:67}.

\subsection{The commutator and the difference of tensors}
By the first absolute moment of the low pass kernel and \eqref{eq:67},
\begin{equation}\label{eq:68}
 i g_t+g''+gW_0=e_g,\qquad
 \|e_g\|_{L^1L^2}\lesssim Q_R/R.
\end{equation}
Indeed the two errors are the commutator with \(W_0\) and \(L_J(fW_1)\).
More precisely
\[
 \begin{gathered}
 e_g=gW_0-L_J(fW_0)-L_J(fW_1),\\
 (i\partial_t+\partial_x^2)(f-g)+(f-g)W_0=-fW_1-e_g .
 \end{gathered}
\]
The latter source has the same bound.
In these convolution estimates we bound the terms by products of the scalar row norm and matrix norm, so multiplying or contracting on either side has the same bound.

The decisive estimate for the density is
\begin{equation}\label{eq:69}
 Q_R(F-G)\le C R\left(\|f-g\|_2^2(t_1)+\|f-g\|_2^2(t_2)\right)
                  + C\alpha Q_R.
\end{equation}
The gain \(\alpha\) comes from pairing against \(H_f-H_g\) in \eqref{eq:55} with potential \(W_0\).
This tensor has supremum \(L^2\) norm \(O(\alpha)\) and extra source of norm \(O(Q_R/R)\) in \(L^1L^2\).
Our multiplier is \(a_R(\zeta)=R a(\zeta/R)\), where \(a\) is smooth, odd, equals the identity on \([-1,1]\), is constant positive beyond 2, and is comparable to \(\min(\zeta,1)\) on the positive line.
Then \(\zeta a_R(\zeta)\) is comparable to the weight defining \(Q_R\).
Write \(K_1=\mathcal{F}^{-1}a\) in the distributional sense.
The cancellation is
\[
 v K_1(v) = i\mathcal{F}^{-1}(a') \in \mathcal{S}(\mathbb{R}) .
\]
Indeed \(a'\) is smooth and compactly supported.
Since \(K_R(v)=R^2 K_1(Rv)\), the first absolute kernel moment is bounded independently of \(R\).
The difference of the two potentials in the commutator supplies the factor \(v\), so no estimate of the undifferenced kernel at zero is required.
In the commutator act on each of the two product tensors separately.
The kernel difference and \eqref{eq:67} bound its integrated \(L^2\) norm by \(C Q_R\), the unacted-on row costing just its mass norm.
Pairing with the tensor difference thus costs \(O(\alpha Q_R)\), as does the source since \(\|a_R\|_\infty=O(R)\).
The boundary terms give the first term of \eqref{eq:69}.
This use of the tensor difference controls even a low-frequency density made by two omitted high frequencies.

\section{Coercivity of the smoothed Morawetz action}\label{sec:action}

\subsection{Choosing one weight before truncating}
In Section~\ref{sec:10} the action could be integrated before taking a singular limit of the weight.
Here a forcing error acts on the weight itself, so the parameter must stay strictly positive.

For the truncated row \(g\) put \(s(x)=\int_{-\infty}^x P,\ \ell=\int P,\ j=\operatorname{Im}(g'g^*)\), \(D_0=P|g'|^2-|g'g^*|^2\).
For \(a>0\) set
\[
 k=\pi/(\ell+2a),\quad w=\csc(k(s+a)),\quad b=k\cot(k(s+a)),\quad
 h=k^{-1}\log\tan(k(s+a)/2).
\]
Thus \(h_s=w,\ w_s=-wb,\ w_{ss}=w(k^2+2b^2)\) and \(\int_0^\ell h(s)ds=0\).
The action
\[
 \mathcal{A}(g)=\int h(s)j\,dx
\]
is invariant under \(g\mapsto e^{i\nu x}g\), because the additional term is \(\nu\int_0^\ell h(s)\,ds=0\).
For the exact force of \eqref{eq:14}, the local laws are
\[
 P_t=-2j',\qquad j_t=(P''/2-2|g'|^2)' + g W' g^*,
 \qquad gW'g^*=P'P^2/2 .
\]
They follow by differentiating, with all undifferentiated Hermitian potentials cancelling.
The derivative of the action with this force is
\begin{equation}\label{eq:70}
 \begin{aligned}
 \mathcal{D}_a(g)
 &=\int w[-2j^2-PP''/2+2P|g'|^2-P^4/6]dx\\
 &=\int [w((P')^2+2D_0)-(w+w_{ss})P^4/6]dx\\
 &=\int w\left[(P'-bP^2)^2+2D_0+(3k^2-1)P^4/6\right]dx .
 \end{aligned}
\end{equation}
Here \(|g'g^*|^2=(P')^2/4+j^2\), and the integrated cross term in the square is \(-2\int w_{ss}P^4/3\).

For masses in a compact neighborhood of a fixed positive subcritical mass choose \(a\) so \(3k^2>1\) uniformly.
At masses approaching \(m_c\) from below or equal to it, impose the fixed positive distance from a single component line.
In either case one can choose one fixed \(a>0\) and a constant \(c>0\) so
\begin{equation}\label{eq:71}
 \mathcal{D}_a(g)\ge c\int (\|G'\|^2+P^4)dx .
\end{equation}
Here \(\|G'\|^2=(P')^2+2D_0\).
We justify the fixed weight at the endpoint, since the limiting singular weight alone would be insufficient with errors.
Write
\(D_a=\int w[(P'-bP^2)^2+2D_0]dx\).
Uniformly for small \(a\) and \(\ell\) near \(m_c\) with the given distance,
\[
 \int P^4 dx\lesssim D_a .
\]
Otherwise along \(a\downarrow0,\ \ell\to m_c\) dilate to \(\int P^4=1\) and \(D_a\to0\).
In mass coordinates put \(d=P^{3/2}\) and \(r(s)=\sin^{3/2}(k(s+a))\).
Then
\[
 \int d^2ds=1,\qquad
 \int w|d_s-3bd/2|^2ds\le9D_a/4 .
\]
On each compact interior interval one can use the inverse of \(s\) on each component where \(P>0\).
Across zeros the function \(d\) extends continuously by zero at their mass coordinates, and its derivative is square integrable for fixed \(a\) by the displayed bound.
Equivalently glue the absolutely continuous pieces by Cauchy--Schwarz, since the image of the zero set has zero measure.
Integrating \((d/r)'\) from the midpoint gives
\[
 |d(s)-d(\ell/2)r(s)|\le C\sqrt{D_a}\,[a+\min(s,\ell-s)] .
\]
Indeed \(1/(wr^2)=\csc^2(k(s+a))\).
Thus \(d\) stays bounded below on every fixed interior subinterval.
For \(e=g/|g|\) the projection \(e^*e\) satisfies
\(D_0dx=\tfrac12 d^2\|(e^*e)_s\|^2ds\).
It tends uniformly there to its midpoint projection in the sense of vanishing difference.
Projecting onto that line loses at most the excluded mass plus a quantity tending to zero, a contradiction.
The same midpoint estimate without normalization gives
\(\int w d^2ds\lesssim\int d^2ds+D_a\) and \(\int b^2d^2ds\lesssim\int d^2ds+D_a\), since \(r\) vanishes to order \(3/2\) in the shifted distance.
Hence the potentially negative term in \eqref{eq:70} is absorbed for small fixed \(a\), as \((1-3k^2)_+=O(a)\) for \(\ell\le m_c\).
The bound for \(b^2d^2\) controls \(\int(P')^2\).
This proves \eqref{eq:71}.

\subsection{Source and force errors}
Now use \eqref{eq:68}.
The mass \(\ell\) varies, and the weight is taken at its current value.
All needed derivatives in \(\ell,s\) are bounded for fixed \(a\).
Let
\[
 \begin{gathered}
 \beta=\sup_t(\|p_0-P\|_1+\|F_0-G\|_1),\qquad D_G=\int\!\int\|G'\|^2\,dx\,dt,\\
 \gamma=R^{-1}\sup_t\inf_{\nu\in\mathbb{R}}\|g'-i\nu g\|_2 .
 \end{gathered}
\]
The real G\^ateaux derivative of \(\mathcal{A}\) satisfies
\[
 |\mathrm d\mathcal{A}(g)[v]|\le C\|v\|_2\|g'\|_2 .
\]
Indeed the variations of \(s\) and \(\ell\) have supremum at most \(2\|g\|_2\|v\|_2\).
In the variation of the current, integrate \(v'\) by parts.
The term with \(h_x=wP\) uses \(\|Pg\|_2\lesssim m\|g'\|_2\).
This proves the estimate for smooth variations and extends the differential to \(L^2\).
Modulation invariance gives
\[
 \mathrm d\mathcal{A}(g)[v]=
 \mathrm d\mathcal{A}(e^{-i\nu x}g)[e^{-i\nu x}v].
\]
At each time we fix \(\nu=\nu(t)\) to minimize \(\|g'-i\nu g\|_2\) in this identity.
There is no differentiation of \(\nu(t)\).
Thus \eqref{eq:68} gives an integrated source error \(O(\gamma Q_R)\).
The same invariance bounds the endpoint actions by \(C\inf_\nu\|g'-i\nu g\|_2\).

The force error is the integral of
\[
 \tfrac12 h(s)\left[p_0' g(F_0-G)g^*+(p_0'-P')P^2\right].
\]
Its absolute spacetime integral \emph{after integration by parts in the second term} is bounded by
\begin{equation}\label{eq:72}
 C\beta^{1/3}(Q_R+D_G).
\end{equation}
For details put \(D(t)=\|p_0'\|_2^2+\|F_0'\|_2^2+\|G'\|_2^2\).
Each density difference has supremum at most \(C\beta^{1/3}D(t)^{1/3}\) by the one-dimensional inequality in Section~\ref{sec:cut}.
Also \(\|P\|_2\lesssim D(t)^{1/6}\) and \(\|P\|_\infty\lesssim D(t)^{1/3}\).
The first term uses \(\|p_0'\|_2\|P\|_2\).
After integration by parts the second uses \(\int P^3+\int P|P'|\lesssim D(t)^{2/3}\).
This gives \eqref{eq:72}.
These differentiations are legitimate for the spatially band-limited row with locally integrable source, or by time regularization and passage in the displayed bounds.

Combining \eqref{eq:68}--\eqref{eq:72} and \(Q_R\le2D_G+2Q_R(F-G)\) proves that whenever \(\alpha,\beta,\gamma\) are sufficiently small and \eqref{eq:71} holds,
\begin{equation}\label{eq:73}
 Q_R\le C\left( |\mathcal{A}(g(t_1))|+|\mathcal{A}(g(t_2))|
           +R\sum_{u=t_1,t_2}\|f(u)-g(u)\|_2^2\right).
\end{equation}
The constant is independent of the interval and cutoff.
The endpoint rank condition for \(g\) follows from that for \(f\) when \(\alpha\) is small.
Its mass is at most the original mass by the cutoff choice.

\section{Exclusion of compact trajectories}\label{sec:rigid}

\subsection{The minimal orbit and its natural time intervals}
If the bound of Theorem~\ref{thm:row} fails, center at the midpoint in \(B\) of segments with \(B\to\infty\).
By \eqref{eq:66} pass, after symmetries, to strong limiting data.
The solution has infinite \(B\) on either side, since otherwise Section~\ref{sec:row} and stability on the bounded side contradict the sequence.
The endpoint distance condition passes on every compact part of the lifespan, since \(\delta_1\) is Lipschitz.
Indeed such a part eventually lies within the approximating segments, as an earlier endpoint would have bounded \(B\) by stability there.
The same compactness statement at arbitrary times on this solution gives precompactness of the orbit modulo the symmetries.
In these passages a finite end of a maximal lifespan with finite \(B\) is impossible by Section~\ref{sec:row}.
If a limiting solution extends past a finite comparison interval, continuous dependence through its endpoint bounds every shorter comparison.
This also covers sequences of restricted segments.

We make explicit the few consequences of this assertion needed here.
Parameterize by \(s_B\) on the entire real line, and divide it into unit intervals indexed by integers.
On each corresponding physical interval \(I_i\) there are a frequency width \(N_i>0\) and a center \(\xi_i\) such that throughout the interval, for every \(\epsilon>0\), all but \(\epsilon\) mass is in a spatial interval of radius \(C_\epsilon/N_i\) and in a frequency interval of radius \(C_\epsilon N_i\) about \(\xi_i\).
Moreover
\begin{equation}\label{eq:74}
 |I_i|\asymp N_i^{-2},\qquad N_{i+1}\asymp N_i,\qquad
 |\xi_{i+1}-\xi_i|\lesssim N_i .
\end{equation}
Indeed normalize data at the integer times in a compact set modulo component isometries.
Such representatives can be chosen by covering the orbit in the quotient metric by successively finer finite nets, aligning each refinement to its parent with summable errors.
Equivalently every sequence of normalized representatives is precompact after alignment.
Every resulting limit has infinite \(B\) in both directions by the same perturbation argument.
The time to reach the next unit of \(B\) is finite, positive and continuous for these data by local dependence and strict increase.
Compactness on this normalized segment gives the tightness and length statements.
Comparing the two normalizations at the common endpoint gives the last two assertions, since a compact family of nonzero \(L^2\) data has uniformly absolutely continuous spatial and frequency masses.
This reasoning works also for limits of shifted normalized trajectories.

For \(R\ge C\max_i N_i\) on a finite block one has
\begin{equation}\label{eq:75}
 Q_R\gtrsim\sum_i N_i .
\end{equation}
In normalized coordinates a fixed bounded spatial frequency annulus carries a uniformly positive integral of the squared Fourier norm of \(F\), with the full derivative weight.
Indeed the normalized data range in a compact set modulo translations and component rotations.
The map to \(F\) is continuous into \(L^1\) and a nonzero \(F\) cannot have its Fourier transform supported at zero.
A finite cover gives one annulus for the whole family. Rescaling and integrating over each \(I_i\) gives a contribution \(\gtrsim N_i^3|I_i|\asymp N_i\) by \eqref{eq:74}.

\subsection{\texorpdfstring{T\kern0.04em wo}{Two} alternatives for the frequency widths}
Here \(K=\sum_i N_i\) is the sum of widths on a finite block.
First suppose there are blocks with \(\max_i N_i=o(K)\).
After a single Galilean boost puts the first frequency center at zero, \eqref{eq:74} gives \(|\xi_i|\le C K\) throughout the block.
For a sufficiently large \emph{fixed} \(A\) a dyadic \(R\in[AK,2AK]\) therefore contains all the frequency cores for each fixed accuracy on sufficiently late blocks.
Uniform tightness yields \(\alpha,\beta,\gamma\to0\).
For \(\alpha,\gamma\) use the flat part of the cutoff on the translated frequency cores, bounding the remaining derivative by \(O(R)\) times the tail norm.
For \(\beta\) the densities are unaffected by modulation and uniformly tight under spatial approximation to the identity in normalized variables.
Hence \eqref{eq:73} gives \(Q_R=o(K)\), contrary to \eqref{eq:75}.

Otherwise take longer and longer blocks, for instance indices \([-n,n]\).
Along a subsequence \(\max_i N_i\ge c\sum_i N_i\).
Recenter at a maximizing index, normalize its width to one and center to zero, and pass to a compact limit.
At least one side has increasingly many indices before the block ends, and the sum of their normalized widths is bounded by \(1/c\).
By \eqref{eq:74}, convergence on fixed parameter windows and a diagonal subsequence, the limiting orbit on that side has
\[
 \sum N_i<\infty,\qquad N_i\to0,\qquad \xi_i\to\xi_\infty .
\]
Indeed for each fixed index the ratios have positive finite bounds from \eqref{eq:74}, and the finite sums pass to the limit.
Time reversal with conjugation if necessary and a fixed boost give a forward ray with \(\xi_\infty=0\).
Its physical length is infinite by \eqref{eq:74}.
The orbit retains the distance condition at the endpoint mass.

\subsection{Regularity on a ray of summable widths}
We give the regularity argument on this ray.
For all sufficiently large fixed \(R\) the parameters in \eqref{eq:73} are uniformly small, since the widths and centers are bounded and the normalized tails are uniform.
As \(t\to\infty\) the Fourier mass concentrates at zero.
Thus \(\|f-g\|_2(t)\to0\) and \(\|g'\|_2(t)\to0\).
Passing to the limit in \eqref{eq:73} from a fixed starting point, denoted by 0, proves finiteness of \(Q_R\) on the ray.
The equation for \(f-g\) following \eqref{eq:68}, integrated \emph{backwards} from that end using Hermiticity, gives
\[
 \sup_{t\ge0}\|f-g\|_2(t)\le C Q_R/R.
\]
Consequently the initial quadratic error in \eqref{eq:73} is absorbed for large \(R\), as it is bounded by \(C\alpha Q_R\).
In particular
\begin{equation}\label{eq:76}
 Q_R\lesssim |\mathcal{A}(L_J f(0))|,\qquad
 R\|\mathbf{1}_{|D|>2R}f(0)\|_2\lesssim |\mathcal{A}(L_J f(0))|.
\end{equation}

Put \(d_R=\|\min(|D|,R)f(0)\|_2\).
If it is unbounded, then \(\mathcal{A}(L_J f(0))=o(d_R)\).
Indeed the vectors \(g'/d_R\) are bounded in \(L^2\) and tend weakly to zero by testing bounded frequencies, whereas \(h(s_g)g\) converges strongly in \(L^2\) because \(a\) is fixed.
Hence
\[
 0\le d_{4R}-d_{2R}\le 2R\|\mathbf{1}_{|D|>2R}f(0)\|_2=o(d_R).
\]
Given \(\epsilon>0\), monotonicity therefore gives \(d_{4R}\le 2^\epsilon d_{2R}\) for sufficiently large dyadic \(R\).
Iteration gives \(d_R=O_\epsilon(R^\epsilon)\) for every \(\epsilon>0\), also true in the bounded case.
Dyadic summation gives \(f(0)\in H^s\) for every \(s<1\).
Take \(1/2<s<1\).
By Sobolev embedding, \(\|P(0)\|_\infty\lesssim_s\|f(0)\|_{H^s}^2\).
Since \(h_x=wP\), the Lipschitz constant of \(h(s_g)\) at time zero is bounded in terms of \(a,m,s\) and \(\|f(0)\|_{H^s}\), uniformly in \(R\).
The difference formula for multiplication on \(H^{1-s}\) and fractional duality now give
\[
 |\mathcal{A}(g(0))|
 \le \|g'(0)\|_{H^{s-1}}\|(h(s_g)g)(0)\|_{H^{1-s}}
 \lesssim_{a,m,s,\|f(0)\|_{H^s}}\|g(0)\|_{H^s}^2 ,
\]
again uniformly in \(R\).
By \eqref{eq:76} and monotone convergence
\[
 Q_\infty=\int_0^\infty\!\int\|F'\|^2dxdt<\infty .
\]

Finally \(\int\sup_y\|f W'(\cdot+y)\|_2dt\lesssim Q_\infty\) on every subray, with its own integral on the right, by \(\|p\|_\infty^3\lesssim m\|p'\|_2^2\) and \(\|p'\|_2\le\|F'\|_2\).
To identify the primitive, truncate both \(p,F\) at the same frequency and let the cutoff increase.
On compact time intervals \(p',F'\in L^2_{t,x}\) and \(p,F\in L^2_{t,x}\), so the differentiated products converge in \(L^1_{t,x}\).
The bounds \eqref{eq:53} identify the limit with \(W\).
In particular,
\[
 \|W\|_\infty \le \|W'\|_1 \le \frac12\|p'\|_2\|p\|_2
 \lesssim m^{2/3}\|p'\|_2^{4/3}\in L^{3/2}_t \subset L^1_{\mathrm{loc}} .
\]
Here \(\|p\|_2^2\le m\|p\|_\infty\).
Apply \(\partial_x L_J\) to \eqref{eq:14}.
The first absolute moment of the differentiated kernel is bounded uniformly in \(J\).
Writing the difference of translated potentials as an integral of \(W'\) bounds the commutator in \(L^1([t,\infty);L^2)\) by \(C\int_t^\infty\sup_y\|f W'(\cdot+y)\|_2\,ds\).
Backwards mass estimation from infinity, where the differentiated cutoff tends to zero, gives
\[
 \|(L_J f)'(t)\|_2\le C\int_t^\infty\!\int\|F'\|^2dxds .
\]
Let \(J\to\infty\).
This gives \(H^1\) data and derivative norm tending to zero.
The resulting regularity persists by Section~\ref{sec:2.3}.
Conservation of the row energy \eqref{eq:26} now forces \(e(f)=0\).
For a general row this conservation also follows directly by approximation, since \(fW'=pp'f/2\) and the kinetic and potential derivatives cancel by the continuity equation.
The sharp scalar inequality \(\int |v|^6\le(4/\pi^2)\|v\|_2^4\|v'\|_2^2\) on \(|f|\) gives
\(e(f)\ge(1-m^2/m_c^2)\|f'\|_2^2\).
At equality at \(m_c\) the modulus is a positive scalar optimizer and the direction is constant, since \(|f'|^2-|(|f|)'|^2=|f|^2|(f/|f|)'|^2\) there.
Both possibilities contradict the choice of orbit.
This excludes the final case and proves Theorem~\ref{thm:row} by the first-failure argument.

\section{Return to the centered equation}\label{sec:return}
\begin{proof}[Proof of Theorem~\ref{thm:unweighted}]
Return to the notation of the introduction, with \(m,n\) the physical marginal densities.
The zero solution is immediate.
For positive mass let \(f,g\) be the moving frames of the two coefficient rows in \eqref{eq:18}.
The raw rows have squared norm \(\sum_j\sigma_j^2\); by \eqref{eq:19} each moving frame has mass \(\sum_j\log(1+\sigma_j^2)=M/2\).
On the intersection of their lifetimes, \(m=2|f|^2\) and \(n=2|g|^2\).
Thus for any compact subinterval \(J\) there,
\[
 \int_J\big(\||D_u|^{1/2}m\|_2^2+\||D_v|^{1/2}n\|_2^2\big)\,dt
 \le 4B(f;J)+4B(g;J).
\]
Below threshold Theorem~\ref{thm:row} bounds the right side independently of \(J\).
At threshold a positive second singular value gives a uniform lower bound for \(\delta_1\) in both directions, so the same conclusion holds.
Exhausting the maximal interval gives \eqref{eq:47}, so the marginal criterion of Theorem~\ref{thm:criterion} yields global existence and scattering.
For \(H^1\) data, persistence follows from Section~\ref{sec:4} and convergence in \(H^1\) from Section~\ref{sec:11.1}.
The finite spacetime \(L^4\) norm follows by the local bound across the two conformally compactified endpoints as in Section~\ref{sec:7.1}.

\paragraph{The scalar threshold.}
It remains to treat \(M=M_c\) and \(\rank\mathcal{B}q_0=1\).
By \eqref{eq:39} each factor solves \eqref{eq:38} at mass \(m_c=M_c/2=\pi\sqrt3\).
Writing \(f=\sqrt2\,u\) and denoting the scalar ground state by \(Q\), we obtain
\[
 i u_t+u_{xx}+|u|^4u=0,\qquad
 Q(x)=3^{1/4}\sech(2x)^{1/2},\qquad
 \|u\|_2^2=\|Q\|_2^2=\frac{\pi\sqrt3}{2}.
\]
In particular the three masses are related by \(M_c=2m_c=4\|Q\|_2^2=2\pi\sqrt3\).

For a scalar row \(F=p\), so finiteness of \eqref{eq:52} gives finite \(Y\) by Section~\ref{sec:row}, hence finite \(L^6_{t,x}\) by \eqref{eq:15}.
Conversely, on an interval \(J\) starting at \(t_0\),
\[
 \|u\|_{L^5_t L^{10}_x(J)}
 \lesssim\|u(t_0)\|_2+\||u|^4u\|_{L^{6/5}_{t,x}(J)}
 =\|u(t_0)\|_2+\|u\|_{L^6_{t,x}(J)}^5
\]
by the retarded Strichartz estimate. For the unrestricted integral this follows from \eqref{eq:15}, interpolation and duality.
Successive bisection of the \(L^{6/5}\) source mass partitions \(s<t\) into sibling rectangles, with \(s\) in the left child and \(t\) in the right. An arbitrarily small positive integrable density avoids flat intervals.
Disjoint output intervals at generation \(j\) give the summable factor \(C2^{j/5-5j/6}\); time reversal handles the other direction.
Thus finite \(L^6_{t,x}\) gives an \(L^1_tL^2_x\) nonlinearity and finite \(Y,B\) by \eqref{eq:15}.
The scalar solution classes and maximal lifetimes agree by local uniqueness, and a finite endpoint forces divergence of the critical norm.

For a maximal scalar \(L^2\) solution, forward blowup means \(\|u\|_{L^6_{t,x}([0,T_+)\times\mathbb R)}=\infty\) at the forward endpoint \(T_+\), finite or infinite~\cite[Theorem~1(3) and the following remark]{Dodson24}.
At \(\|u(0)\|_2=\|Q\|_2\), Dodson's Theorem~5~\cite{Dodson24} classifies both cases without a symmetry or energy hypothesis.
We use only the infinite-time case: if the norm diverges at \(+\infty\), then \(u\) is the soliton up to phase, dilation, translation and Galilean boost. Thus \(f\) is \eqref{eq:42}, since \(\sqrt2\lambda^{1/2}Q(\lambda x)=\phi_{2\lambda}(x)\).

For \(T=T_+<\infty\) we recover the normalization directly from the symmetry rather than from the printed formula (1-15) of~\cite{Dodson24}. Set
\[
 w(s,y)=s^{-1/2}e^{iy^2/(4s)}u(T-1/s,y/s),\qquad s>1/T .
\]
This preserves the equation by approximation on compact subintervals, and preserves mass and the spacetime \(L^6\) norm by change of variables.
Hence \(w\) blows up at infinity. Applying the infinite-time case from any interior time gives \eqref{eq:42} for \(\sqrt2\,w\).
Substitution in \(f(t,x)=\sqrt{2s}\,e^{-isx^2/4}w(s,sx)\), \(s=(T-t)^{-1}\), gives \eqref{eq:41} with \(x_*=2\xi\) and \(c=x_0\).
Conjugation and time reversal give the backward assertion.
The soliton density has constant positive squared half-derivative norm.
For a pseudoconformal soliton it is a positive constant times \(|t-T|^{-2}\), integrable at infinity and divergent at \(T\).

\paragraph{Recombination.}
Write \(I_f=(T_f^-,T_f^+)\), \(I_g=(T_g^-,T_g^+)\) for the maximal intervals through zero.
By Section~\ref{sec:11.1} the DS-I interval is
\[
 I=\big(\max(T_f^-,T_g^-),\ \min(T_f^+,T_g^+)\big).
\]
Thus only the first pole in the chosen direction counts. The other factor extends through that time or has a simultaneous pole.

On an infinite regular ray, \eqref{eq:47} and its proof on that ray show that scattering fails precisely when a scalar critical norm diverges.
Only a traveling wave has this property at infinity.
When neither factor binds, the \(L^4\) conclusion and the \(H^1\) upgrade follow as in the higher-rank case.
If one binds, the strip argument of Section~\ref{sec:8.3} still gives divergence of the fourth-power integral.
Indeed the other factor either binds or scatters in \(L^2\), so its mass is tight on the scale \(1+|t|\).
Near a finite endpoint a regular factor is tight on a bounded scale by continuity, and a singular one on scale \(|t-T|\).
These alternatives need no moment assumption.
\end{proof}

\pdfbookmark[1]{Scope of the computations}{computations}
\section*{Scope of the computations}
The program checks polynomial identities for the kernel, frame, sharp inequality, virial laws and rank-one quotient.
It tests two rank-two jets, two spatial profiles, finite matrices and the crossing in Section~\ref{sec:11.4} at \((c,d)=(3/5,4/5)\).
Gaussian rational jets in dimensions one through four test the tensor derivative, pressure and energy exchange.
Other checks cover the flux sign, the crossing for \((1,0),(1,1)\), the mass-coordinate square, the rank-one reparametrization and the scaling in Section~\ref{sec:row}.
The weights, cumulative errors, convolution and multiplier inequalities are tested on finite grids.
The spacetime estimates, compactness and classification are analytic.

\clearpage
\pdfbookmark[1]{References}{bibliography}

\pdfbookmark[1]{Acknowledgments and Disclosure}{disclosure}
\section*{Acknowledgments and Disclosure}
Qian Peng and Peiwei Wu conceived the research program, shaped the mathematical framework and proof strategy, reviewed and revised the manuscript, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, verification scripting, and manuscript drafting.

\end{document}